\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,textwidth=15.65cm,textheight=22.55cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={Positivity of the signed six-fold circle form},
  pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng},
  pdfsubject={Mathematics},
  pdfkeywords={}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi

\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}

\title[The signed six-fold circle form]{Positivity of the signed six-fold circle form}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.78\linespacing\@plus.25\linespacing\@minus.12\linespacing}%
  {.28\linespacing}{\normalfont\normalsize\bfseries\raggedright}}
\makeatother
\date{}
\subjclass[2020]{Primary 42B10; Secondary 47A63, 65G40, 33E05}
\keywords{Fourier restriction, signed quadratic form, elliptic integrals, interval arithmetic, Schur test, spectral comparison}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\newcommand{\Sa}{\mathbb S}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\one}{\mathbf1}

\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\ip}[2]{\left\langle #1,#2\right\rangle}
\DeclareMathOperator{\Rea}{Re}
\DeclareMathOperator{\TV}{TV}
\DeclareMathOperator{\AGM}{AGM}
\begin{document}
\begin{abstract}
We prove positivity of Becker's full signed six-fold circle form on independently antipodal complex triple functions, with equality exactly for constants and a sufficient shape-weighted gap of $1/100000$. The computer-assisted proof combines exact radial coarea, analytic singular-tail and uniform high-charge estimates, and finite outward-rounded IEEE~754 binary64 interval certificates.
\end{abstract}
\maketitle

\section{Introduction}
Let \(\sigma\) be unnormalized arclength measure on the unit
circle \(\Sa^1\subset\R^2\). Put
\[
 S(v)=v_1+v_2+v_3,\qquad
 \rho=\sigma*\sigma*\sigma .
\]
We identify \(\R^2\) with \(\C\) when convenient.
Let \(\mathcal H\) be the closed complex subspace of
\(L^2((\Sa^1)^3,\dd\sigma^3)\) of functions satisfying
\begin{equation}\label{eq:antipodal}
 f(\epsilon_1v_1,\epsilon_2v_2,\epsilon_3v_3)=f(v_1,v_2,v_3)
                 \quad(\epsilon_1,\epsilon_2,\epsilon_3\in\{-1,1\})
\end{equation}
in the \(L^2\) sense. For \(f\in\mathcal H\) denote by \(h_f\)
the density of the pushforward \(S_*(f\dd\sigma^3)\)
with respect to planar Lebesgue measure. This exists because
\(S_*(\dd\sigma^3)=\rho(s)\dd s\) is absolutely continuous,
and absolute continuity is preserved under pushing forward
\(L^1\) densities. Here \(f\in L^1(\dd\sigma^3)\) by finiteness
of the underlying measure and the Cauchy--Schwarz inequality.
The same definition applies to the integrable density \(|f|^2\).

Consider the real-valued Hermitian quadratic form
\begin{equation}\label{eq:Q}
 \mathcal Q(f)=\int_{\R^2}(|s|^2-1)
   \left[\rho(s)h_{|f|^2}(s)-|h_f(s)|^2\right]\dd s .
\end{equation}
On the real subspace of \(\mathcal H\), this equals the
six-variable form in Becker \cite[Conjecture 1]{BeckerPre},
\cite[Conjecture 1.1]{Becker}. Indeed change the sign of
each of the last three circle variables using
\eqref{eq:antipodal}; the delta constraint that the sum
of the six variables vanishes becomes the equality of the two
triple sums. The first two-variable-fiber contribution
integrates to \(\rho h_{f^2}\), and the product contribution
integrates to \(h_f^2\). Taking the complex polarization
gives \eqref{eq:Q}. The sign factor \(|s|^2-1\) is retained:
it is negative on the unit disk and positive outside it.

The conjecture is stronger than the signed tensor-product
inequality of Carneiro, Foschi, Oliveira e Silva and Thiele
\cite[Conjecture 1.4]{CFOT}, part of their program for the
sharp circle restriction inequality. Becker's localized
cylinder theorem \cite[Theorem 1.2]{Becker} establishes the
sign on functions supported near the projective diagonal.
Earlier works \cite{OTZ,BTZ}, as described in Becker's paper,
verify the form over finite Fourier-mode ranges. Neither type of restriction appears in the theorem below. Yaojun Wang \cite{Wang} has announced the ordinary sharp endpoint Stein--Tomas inequality on the circle, with constant functions as global maximizers, in his preprint first posted 31 October 2026 and revised 27 November 2026. The revised paper also gives an improved extension inequality with an \(L^1\) remainder, explicitly bypassing the signed conjecture of \cite{CFOT}. The public Lean main statements establish the corresponding results from explicit literature inputs and a Frank--Lieb--Sabin trial sequence for the remainder optimum. We credit Wang for the earlier ordinary endpoint result; the present theorem addresses the signed triple form.

\subsection{The stronger signed question}
The ordinary sharp inequality concerns a one-variable input to a linear extension operator, while the signed inequality of Carneiro, Foschi, Oliveira e Silva and Thiele tests a special tensor \(f(v)=g(v_1)g(v_2)g(v_3)\). Becker's signed quadratic question, in contrast, allows all independently antipodal triple functions, without a common one-variable factor, symmetry under permutations, positivity, angular localization, or frequency truncation. Nonnegativity on the identical-factor tensors is not itself a proof of nonnegativity on their linear combinations, because a quadratic form has cross terms. The sign-changing weight \(|s|^2-1\) is preserved throughout: direct positivity of the fiber variance is insufficient because the interior of the unit disk contributes with negative sign. The radial coarea reduction and shape-weight inequalities account for that sign change. Our theorem proves positivity on the whole triple space, the exact constant-only kernel (the constant null direction itself was already known to Becker), and a uniform explicit lower bound on the weighted variance in that space. These are the mathematical contributions distinguished from the known ordinary endpoint and from the earlier local and finite-band signed results and Becker's rotation reduction. The targeted literature review did not locate a statement covering this full signed scope.

For \(\theta\in[0,2\pi)\), \((u,v)\in X=[0,\pi)^2\), define
the actual relative representation
\[
 F(\theta,u,v)=f(e^{i\theta},e^{i(\theta+u)},e^{i(\theta+v)}).
\]
By independent antipodality these values specify \(f\) on the
whole triple space. For the four relative sign choices
\(\epsilon=(\epsilon_2,\epsilon_3)\in\{-1,1\}^2\) set
\begin{equation}\label{eq:shapes}
 B_\epsilon(u,v)=1+\epsilon_2e^{iu}+\epsilon_3e^{iv},\qquad
 a_\epsilon=|B_\epsilon|^2,\quad b_{\max}=\max_\epsilon a_\epsilon .
\end{equation}
Put
\begin{equation}\label{eq:defW}
 \begin{split}
 p(t)&=\rho(\sqrt t)/2,\qquad A(t)=(t-1)p(t),\qquad T=17/2,\\
 W(u,v)&=\sum_\epsilon A(a_\epsilon)
                    -\one_{\{b_{\max}>T\}}A(b_{\max}),\\
 c_f&=\frac{\displaystyle\int_0^{2\pi}\int_X
                       W(u,v)F(\theta,u,v)\dd u\dd v\dd\theta}
                  {\displaystyle 2\pi\int_X W(u,v)\dd u\dd v}.
 \end{split}
\end{equation}
The function \(\rho(r)\) is radial. The expression \(A(1)\)
is defined as its continuous extension, shown below.
Values on null sets are immaterial.

\begin{theorem}\label{thm:main}
The weight \(W\) in \eqref{eq:defW} is bounded and strictly
positive almost everywhere. For every \(f\in\mathcal H\),
\begin{equation}\label{eq:main}
 \frac{\mathcal Q(f)}{4\pi}\ge\frac{1}{100000}\frac1{2\pi}
         \int_0^{2\pi}\int_X W(u,v)
                  |F(\theta,u,v)-c_f|^2\dd u\dd v\dd\theta .
\end{equation}
In particular \(\mathcal Q(f)\ge0\), and equality holds if and only if the independently antipodal, possibly complex-valued triple function \(f\) is constant almost everywhere with respect to \(\dd\sigma^3\).
\end{theorem}

The proof uses actual coarea formulas in the radial receiver,
an analytic estimate of its singular endpoint, exact signed
integral-kernel comparison on the full radial Hilbert space,
and outward interval arithmetic for finitely many compact
partitions. For the two low charges where a direct absolute
Schur comparison is insufficient, a rank-one form upper
bound isolates the top eigenvalue and an actual residual
gives a certified enclosure. All high charges are treated
simultaneously by a total-variation estimate for the true
oscillatory phase. The compact numerical inequalities use the complete C++17 and Python interval-arithmetic data accompanying the proof in Section~\ref{sec:interval}. The coefficient \(1/100000\)
is a sufficient weighted gap, not an optimal constant.
In particular no unweighted spectral gap is claimed.

\section{Radial density and the signed form}
\label{sec:density}
We use the elliptic \emph{parameter} convention
\[
 K(m)=\int_0^{\pi/2}(1-m\sin^2\vartheta)^{-1/2}\dd\vartheta,\quad
 E(m)=\int_0^{\pi/2}(1-m\sin^2\vartheta)^{1/2}\dd\vartheta .
\]
This is the convention obtained from the elliptic modulus
\(k\) by \(m=k^2\).

\begin{lemma}\label{lem:density}
For \(0\le r<1\) and \(1<r\le3\), respectively, the
three-circle convolution density is
\begin{equation}\label{eq:rho}
 \rho(r)=
 \begin{cases}
 \displaystyle\frac{16}{\sqrt{(r+1)^3(3-r)}}\,
        K\!\left(\frac{16r}{(r+1)^3(3-r)}\right),&0\le r<1,\\[6pt]
 \displaystyle\frac{4}{\sqrt r}\,
        K\!\left(\frac{(r+1)^3(3-r)}{16r}\right),&1<r\le3.
 \end{cases}
\end{equation}
It vanishes for \(r>3\). In particular \(A\) is bounded on
\([0,9]\) with continuous extension \(A(1)=0\).
\end{lemma}
\begin{proof}
The standard two-circle density is \(\sigma*\sigma(z)=
4/(|z|\sqrt{4-|z|^2})\) for \(0<|z|<2\), zero
outside the disk; see \cite[Lemma 2.1]{CFOT}.
For completeness the two-to-one map
\((\alpha,\beta)\mapsto e^{i\alpha}+e^{i\beta}\) has
absolute Jacobian \(|\sin(\alpha-\beta)|\) at regular
points. For a given image radius \(r\in(0,2)\),
\(\cos(\alpha-\beta)=r^2/2-1\), hence
\(|\sin(\alpha-\beta)|=r\sqrt{4-r^2}/2\).
Summing the two regular preimages proves the formula.
The singular locus is \(\sin(\alpha-\beta)=0\), a finite union of one-dimensional curves in the angular torus, of two-dimensional measure zero. Ordinary coarea on its regular complement therefore yields the density almost everywhere.

To convolve once more fix the image at \((r,0)\), \(r\ge0\).
Write \(a=(r-1)^2,\ b=4-a\). The squared distance from
the image to \(e^{i\alpha}\) is
\(a+4r\sin^2(\alpha/2)\).
The angular integral for the third convolution is thus
\[
 \rho(r)=16\int_0^{\pi/2}
       \frac{\one_{\{a+4r\sin^2\vartheta<4\}}\dd\vartheta}
       {\sqrt{a+4r\sin^2\vartheta}
        \sqrt{b-4r\sin^2\vartheta}} .
\]
The factor \(16\) includes doubling from \(\alpha/2\)
and reflection about \(\pi/2\). The support restriction
also follows immediately from the triangle inequality.
When \(0\le r<1\), one has \(a>0,b-4r>0\) and the indicator
is one. Put \(z=\tan\vartheta\).
The integral divided by \(16\) becomes
\[
 \int_0^\infty\frac{\dd z}
       {\sqrt{a+(a+4r)z^2}\sqrt{b+(b-4r)z^2}}.
\]
Now take \(z=\sqrt{a/(a+4r)}\tan w\).
Straight substitution gives
\[
 \frac1{\sqrt{(a+4r)b}}\int_0^{\pi/2}
    \frac{\dd w}
    {\sqrt{1-m\sin^2w}},\qquad
 m=1-\frac{a(b-4r)}{(a+4r)b}.
\]
Since \(a+b=4\), \(a+4r=(r+1)^2\),
\(b=(r+1)(3-r)\), the prefactor and \(m\)
are those in the first line of \eqref{eq:rho}.

When \(1<r<3\), the indicator restricts
\(0\le\sin\vartheta<\sqrt{b/(4r)}\).
Substitute \(\sin\vartheta=\sqrt{b/(4r)}\sin u\).
The integral divided by \(16\) becomes
\[
 \frac1{\sqrt{4r}}\int_0^{\pi/2}
 \frac{\dd u}{\sqrt{a+b\sin^2u}
                   \sqrt{1-(b/(4r))\sin^2u}}.
\]
The same tangent substitution, now with \(a+b=4\), gives
prefactor \(1/(4\sqrt r)\) and parameter
\(1-a(1-b/(4r))/4=b(a+4r)/(16r)\).
This yields the second line of \eqref{eq:rho}, with the
value at \(3\) obtained by its left limit.
These identities agree with Becker's stated three-circle
density \cite[following Lemma 9]{BeckerPre}.

It remains to check the weighted continuity at \(r=1\).
For \(0<\eta\le1\), the substitution \(z=\cos\vartheta\)
gives
\begin{equation}\label{eq:Keta}
 K(1-\eta)=\int_0^1\frac{\dd z}
          {\sqrt{1-z^2}\sqrt{z^2+\eta(1-z^2)}} .
\end{equation}
If \(z\le1/2\), the first inverse square root is at most
\(2/\sqrt3\), and
\(z^2+\eta(1-z^2)\ge z^2+3\eta/4\).
The resulting elementary inverse hyperbolic sine integral
is \(O(1+\log(1/\eta))\).
If \(z\ge1/2\), the second inverse square root is at most
\(2\), and the remaining inverse square root is integrable.
Thus \(K(1-\eta)=O(1+\log(1/\eta))\).
The complementary elliptic parameter at \(r\) near \(1\)
on either side is comparable to \(|r-1|^3\), as follows
by factoring the numerators in \eqref{eq:rho}.
Consequently \((r^2-1)\rho(r)\to0\) as \(r\to1\).
Away from \(1\) the density is bounded on its compact
support (using the endpoint values from the formulas).
This proves the stated boundedness and extension of \(A\).
\end{proof}

\begin{lemma}\label{lem:formbound}
The form \(\mathcal Q\) is bounded and continuous on
\(\mathcal H\), and satisfies
\(\mathcal Q(f+c)=\mathcal Q(f)\) for every \(c\in\C\).
\end{lemma}
\begin{proof}
Disintegrate \(\dd\sigma^3\) over \(S\) into its probability
fiber measures with base mass density \(\rho(s)\).
The Cauchy--Schwarz inequality on a fiber gives
\[
 |h_f(s)|^2\le \rho(s)h_{|f|^2}(s).
\]
This is also obtained by writing the corresponding
conditional expectation of \(f\) with respect to \(S\)
and applying conditional Cauchy--Schwarz. The two terms
in brackets in \eqref{eq:Q} are therefore absolutely
integrable after multiplication by \(\bigl||s|^2-1\bigr|\):
using the bound \(\bigl|(|s|^2-1)\rho(s)\bigr|\le
2\norm A_\infty\), each absolute integral is at most
\(2\norm A_\infty\norm f_2^2\).
For the polarized form, the cross term
\(\rho h_{f\overline g}\) is bounded in absolute integral by the
same weight bound times \(\int|fg|\dd\sigma^3\), which is
at most \(\norm f_2\norm g_2\); the other cross term
\(h_f\overline{h_g}\) is bounded by weighted Cauchy--Schwarz
using the respective fiber bounds. Hence the polarized form
is bounded on the product of Hilbert spaces, giving continuity.

Finally substituting \(h_{f+c}=h_f+c\rho\) and
\[
 h_{|f+c|^2}
  =h_{|f|^2}+2\Rea(\overline c\,h_f)+|c|^2\rho
\]
shows that the cross and constant terms cancel in the
bracket of \eqref{eq:Q}. This proves the asserted translation
invariance, including vanishing on constants.
\end{proof}

\section{Exact rotation receiver and high-radius removal}
\label{sec:receiver}
For an integer \(d\), the charge-\(d\) space is the subspace
of \(\mathcal H\) obeying
\[
 f(e^{i\theta}v_1,e^{i\theta}v_2,e^{i\theta}v_3)
   =e^{id\theta}f(v_1,v_2,v_3).
\]
Only even \(d\) occur because simultaneous rotation by \(\pi\)
changes each input sign. Write the corresponding relative
profile as \(F_d(u,v)\), so \(F(\theta,u,v)=e^{id\theta}F_d(u,v)\)
on the given sector.

For \(t\ge0\), introduce the weighted coarea pushforwards
\begin{equation}\label{eq:H}
 H_{i,d}F_d(t)=
       \int_X \delta(t-a_i(u,v))e^{-id\arg B_i(u,v)}
               F_d(u,v)\dd u\dd v
\end{equation}
where \(i\) indexes the four sign classes.
The pushforward density notation in \eqref{eq:H} means
integration against radial tests, e.g. the result of pairing
with a test \(\chi(t)\) is the integral over \(X\) with
\(\chi(a_i)\) inserted. The maps \(a_i\) are nonconstant
real-analytic functions; critical sets are null in \(X\),
so their pushforwards of integrable densities have a.e.
densities by coarea. The real-analytic nonconstant radius map has \(a_i=0\) on a null set. There define the phase factor \(e^{-id\arg B_i}=1\) measurably; this changes no pushforward integral.

\begin{lemma}\label{lem:radial}
For any even \(d\), the exact formula for the form on its sector
is
\begin{equation}\label{eq:radial}
 \frac{\mathcal Q(f_d)}{4\pi}
 =\int_X M(u,v)|F_d(u,v)|^2\dd u\dd v
   -\int_0^9(t-1)\left|\sum_i H_{i,d}F_d(t)\right|^2\dd t,
\quad
 M=\sum_i A(a_i).
\end{equation}
Furthermore the common shape weight \eqref{eq:defW}
is the correct one for the inequality
\begin{equation}\label{eq:reduced}
 \frac{\mathcal Q(f_d)}{4\pi}
 \ge\int_X W|F_d|^2-\int_1^T (t-1)
                     \left|\sum_i H_{i,d}F_d(t)\right|^2\dd t .
\end{equation}
\end{lemma}
\begin{proof}
Use the first angle \(\theta\) over a full interval of
length \(2\pi\). The differences of the other two angles
range over their full circles, which decompose into four
copies extending \(X=[0,\pi)^2\) by sign choices.
For such a sign choice the actual sum is \(e^{i\theta}B_i\).
Its polar coordinates are \(t=a_i\) and
\(\alpha=\theta+\arg B_i\); planar area is
\(\dd s=\frac12\dd t\dd\alpha\).
Thus pairing against test functions of \(t,\alpha\) and
using the actual \(\theta\)-change gives
\[
 h_{f_d}(\sqrt t e^{i\alpha})
     =2e^{id\alpha}\sum_iH_{i,d}F_d(t).
\]
Applying the same formula to the constant function and
to \(|f_d|^2\) gives
\[
 \sum_iH_{i,0}1(t)=p(t)=\rho(\sqrt t)/2,\qquad
 h_{|f_d|^2}(\sqrt t e^{i\alpha})
           =2\sum_iH_{i,0}|F_d|^2(t).
\]
Insert these into \eqref{eq:Q}, and integrate
the angle \(\alpha\) over \(2\pi\) with the area factor
\(1/2\). The first contribution becomes
\[
 4\pi\int_0^9 (t-1)p(t)
               \sum_iH_{i,0}|F_d|^2(t)\dd t
    =4\pi\int_X \sum_i A(a_i)|F_d|^2 .
\]
The second contribution has factor \(4\pi\) times
the second integral of \eqref{eq:radial}.
The change of variables and integrations are justified first
by bounded densities and then by the fiber Cauchy--Schwarz
bound and the continuity in Lemma~\ref{lem:formbound}.

For distinct sign classes, one can choose representatives of the
two sign sums which differ by flipping one of the three
vectors. This is because the classes are all signs modulo
simultaneous reversal: if both relative signs differ, reverse
all three signs of the second representative and then only the
first sign differs. Their two sums differ by a vector of length
two, so the sum of their norms is at least two.
Consequently at most one \(a_i<1\). If one radius is
\(r_-<1\), all other radii satisfy \(r_j\ge2-r_->1\).
Also by expanding \(|1+\epsilon_2e^{iu}+\epsilon_3e^{iv}|^2\)
and averaging signs, \(\sum_i a_i=12\): all cross terms cancel in the sum over the four independent relative sign choices. As \(T=17/2>6\),
at most one radius squared is above \(T\).

At each radial value \(t\), Cauchy--Schwarz in the
four weighted pushforwards gives
\[
 \left|\sum_iH_{i,d}F_d(t)\right|^2
   \le p(t)\sum_iH_{i,0}|F_d|^2(t).
\]
For \(t>T>1\) multiplication by \(t-1\) preserves this
inequality. Integrating this high contribution and using
the coarea definition \eqref{eq:H} gives its upper bound
\(\int_X\one_{\{b_{\max}>T\}}A(b_{\max})|F_d|^2\), because
there is at most one high channel at each shape.
Subtraction from the first term of \eqref{eq:radial}
leaves the weight \(W\). The squared term of
\eqref{eq:radial} for \(t<1\) has favorable sign after
the minus sign, so discarding it is another valid lower
estimate. This proves \eqref{eq:reduced}.
\end{proof}

\section{Pointwise comparison of the shape weights}
\label{sec:weights}
The lower positivity of \(W\) is essential; it is not a
numerically tested fact. We establish all the required
comparisons directly from \eqref{eq:rho}.

\begin{lemma}\label{lem:reflect}
Let \(\Phi(r)=(r^2-1)\rho(r)\).
Its restriction to \([1,3]\) is nondecreasing.
For \(0<u\le1\) it obeys
\begin{equation}\label{eq:reflect}
 \Phi(1+u)\ge c_*|\Phi(1-u)|,\qquad
             c_*=\sqrt{27/32}>10/11 .
\end{equation}
Furthermore
\begin{equation}\label{eq:pA}
 p(t)\ge\pi/\sqrt3\quad(1<t\le9),\qquad
           |A(t)|\le4\pi\quad(0\le t<1).
\end{equation}
\end{lemma}
\begin{proof}
For \(1<r<3\), put \(m=(r+1)^3(3-r)/(16r)\).
Then
\[
 \Phi(r)=4(r^2-1)r^{-1/2}K(m).
\]
The elliptic derivative identity in the parameter convention is
\begin{equation}\label{eq:Kderivative}
 K'(m)=\frac{E(m)-(1-m)K(m)}{2m(1-m)} .
\end{equation}
It follows by differentiating the integral for \(K\) under
its sign for \(0<m<1\), then integrating the derivative of
\(\sin\vartheta\cos\vartheta/\sqrt{1-m\sin^2\vartheta}\)
from \(0\) to \(\pi/2\), whose endpoint values vanish.
For an explicit computation, write \(s=\sin^2\vartheta\).
One has
\[
 2K'(m)=\int_0^{\pi/2}\frac{s\,\dd\vartheta}{(1-ms)^{3/2}},
 \quad E(m)-(1-m)K(m)
         =m\int_0^{\pi/2}\frac{1-s}{\sqrt{1-ms}}\dd\vartheta .
\]
The vanishing integrated derivative above says
\[
 \int_0^{\pi/2}
       \frac{1-2s+ms^2}{(1-ms)^{3/2}}\dd\vartheta=0.
\]
Rearrange it to identify
\(\int(1-s)/\sqrt{1-ms}=(1-m)\int s/(1-ms)^{3/2}\),
giving \eqref{eq:Kderivative}.
Direct differentiation and factoring give
\[
 -m'(r)=\frac{3(r^2-1)^2}{16r^2},\qquad
 1-m=\frac{(r-1)^3(r+3)}{16r},\qquad
 \frac{\dd}{\dd r}\log\!\bigl((r^2-1)r^{-1/2}\bigr)
       =\frac{3r^2+1}{2r(r^2-1)} .
\]
Consequently \(\Phi'(r)\ge0\) follows exactly if
\[
 \frac{E(m)}{K(m)}
  \le 1-m+
      \frac{2m(1-m)(3r^2+1)}
                 {2r(r^2-1)(-m'(r))}
   =\frac{r+3}{6}.
\]
To verify the last simplification, the second term after \(1-m\)
is
\[
 m\frac{(r+3)(3r^2+1)}{3(r+1)^3}
   =\frac{(r+3)(3-r)(3r^2+1)}{48r},
\]
so adding \(1-m\) gives
\[
 \frac{r+3}{48r}
      \bigl[3(r-1)^3+(3-r)(3r^2+1)\bigr]
   =\frac{r+3}{6}.
\]

Now \(E(m)/K(m)=1-m\langle \sin^2\vartheta\rangle_m\),
where the mean is weighted by the positive density proportional
to \((1-m\sin^2\vartheta)^{-1/2}\). That density is a nondecreasing
function of \(\sin^2\vartheta\). For two nondecreasing
functions of a real variable, their covariance under any
probability distribution is nonnegative; this follows by
integrating the product of their differences at two independent
variables, which is pointwise nonnegative.
Apply this with the uniform distribution of \(\vartheta\)
and the two functions \(\sin^2\vartheta\),
\((1-m\sin^2\vartheta)^{-1/2}\).
Since the unweighted mean of \(\sin^2\vartheta\) is \(1/2\),
we have \(\langle \sin^2\vartheta\rangle_m\ge1/2\), so
\(E(m)/K(m)\le1-m/2\).
For \(r\ge1\) one has \((r+1)^3/r\ge8\) by monotonicity
of this expression, whose derivative equals
\((r+1)^2(2r-1)/r^2>0\).
It follows, since \(3-r\ge0\), that
\(m\ge(3-r)/2\ge(3-r)/3\).
Thus \(1-m/2\le1-(3-r)/6=(r+3)/6\).
This proves nondecrease of \(\Phi\), including endpoints
by continuity from Lemma~\ref{lem:density}.

For the two radii \(1-u\) and \(1+u\), the corresponding
complementary parameters in \eqref{eq:rho} are
\[
 \eta_-=\frac{u^3(4-u)}{(2-u)^3(2+u)},\qquad
 \eta_+=\frac{u^3(4+u)}{16(1+u)} .
\]
Clearing their positive denominators, the inequality
\(\eta_-\ge\eta_+\) is equivalent to
\[
 16(1+u)(4-u)-(4+u)(2-u)^3(2+u)
       =u(96-16u^2+u^4)\ge0 .
\]
It follows that \(K(1-\eta_-)\le K(1-\eta_+)\),
since \(K(m)\) increases with its parameter.
The ratio of the positive prefactors of
\(\Phi(1+u)\) and \(|\Phi(1-u)|\) in \eqref{eq:rho}
has square
\[
 \frac{(2+u)^2(4-u^2)}{16(1+u)}
 =1-\frac{u^3(4+u)}{16(1+u)} .
\]
The subtracted fraction increases on \(0<u\le1\)
by the positivity and increase of its factors
\(u^3/(1+u)\) and \(4+u\). Its largest value is \(5/32\)
at \(u=1\). Thus the squared ratio is at least \(27/32\),
which proves \eqref{eq:reflect}.

The lower bound for \(p\) on \(t>1\) is a direct
consequence of \eqref{eq:rho}, \(K(m)\ge\pi/2\),
and \(\sqrt t\le3\).
For negative \(A\), use \eqref{eq:reflect} with
\(c_*>10/11\) and monotonicity of positive \(\Phi\):
\[
 |A((1-u)^2)|\le(11/10)A((1+u)^2)
        \le(11/10)A(4)=(11/10)\,3\sqrt2\,K(27/32).
\]
The classical elliptic identity
\[
 K(1-\eta)=\frac{\pi}{2\AGM(1,\sqrt\eta)}
\]
and the first lower geometric-mean iterate give
\(K(27/32)\le\pi/[2(5/32)^{1/4}]\).
Since \((33\sqrt2/80)^4<5/32\), the last upper for
\(|A|\) is less than \(4\pi\), proving \eqref{eq:pA}.
\end{proof}

\begin{lemma}\label{lem:W}
The uncut shape sum \(M=\sum_iA(a_i)\) satisfies \(M>1\).
The retained weight \(W\) is bounded, \(W\ge0\), and
\begin{equation}\label{eq:Wpositive}
 W\ge\frac{9}{10}A(a_i)
 \quad\text{for every channel }i\text{ with }1<a_i\le T .
\end{equation}
Also \(W>0\) almost everywhere on \(X\).
\end{lemma}
\begin{proof}
There is at most one negative channel \(a_i<1\), as proved
in Lemma~\ref{lem:radial}.
The unsigned sum of positive displacements \(a_i-1\) is
at least \(8\), since \(\sum_i(a_i-1)=12-4=8\).
Applying \eqref{eq:pA} to positive and negative channels
shows
\[
 M\ge 8\pi/\sqrt3-4\pi>1 .
\]
For \eqref{eq:Wpositive}, if all channels have \(a_i\ge1\)
it is immediate, since \(W\) is a sum of retained nonnegative
terms. Otherwise write the negative radius as \(1-u\).
Each other radius is at least \(1+u\); by Lemma~\ref{lem:reflect},
each positive weight is at least \(c_*|A_-|\).
If a high channel is deleted, two positive channels remain.
Let \(P_{\max}\) be their maximum and \(P_{\min}\) their minimum.
Then \(|A_-|\le P_{\min}/c_*\), giving
\[
 W=P_{\max}+P_{\min}-|A_-|
 \ge P_{\max}-(1/c_*-1)P_{\min}
 \ge (2-1/c_*)P_{\max} > (9/10)P_{\max}.
\]
This controls each retained positive weight. If no high
channel is deleted, the third positive channel shows at least
the same bound, indeed \(M\ge P_{\max}\) because the
other two sum to at least \(2c_*|A_-|>|A_-|\).
In this negative case the strict positivity of retained
positive weights implies \(W>0\).

It remains to consider a shape with no negative channel where a
high one is deleted. All retained weights are nonnegative.
If \(W=0\), they must all have \(a_i=1\), since \(A(t)>0\)
for \(t>1\) by the positive density. The total sum of squares
is 12, so the deleted \(a_i\) is 9. Equality in the triangle
inequality for the three unit vectors then requires them all
to coincide up to signs, which is a null set of relative shapes
in \(X\). Without a high deletion, positivity follows directly
from \(M>1\). Boundedness follows from Lemma~\ref{lem:density}
and the finite number of channels. This proves the lemma.
\end{proof}

\section{Coarea of the actual radial Gram kernel}
\label{sec:pair}
For two distinct sign classes use the squared radii \(t,s\).
Introduce
\begin{equation}\label{eq:pairdata}
 \begin{split}
 P(t,s)&=4ts-(t+s-4)^2,\\
 \Omega&=\{(t,s):t,s>0,\ 2<t+s<10,\ P(t,s)>0\},\\
 J(t,s)&=\sqrt{(t+s-2)(10-t-s)P(t,s)},\\
 \cos\phi(t,s)&=\frac{t+s-4}{2\sqrt{ts}},\quad 0<\phi<\pi,\\
 b,c&=\frac{12-t-s\ \pm\
           \sqrt{(10-t-s)P(t,s)/(t+s-2)}}{2}.
 \end{split}
\end{equation}
Here \(b\) is the larger of the last two squared radii.
On this image their common shape weight is
\begin{equation}\label{eq:pairW}
 W(t,s)=A(t)+A(s)+A(b)+A(c)
                    -\one_{\{\max(t,s,b,c)>T\}} A(\max(t,s,b,c)).
\end{equation}

\begin{lemma}\label{lem:pair}
The regular image, reconstructed radii and absolute pair
Jacobian are as in \eqref{eq:pairdata}. For every even \(d\),
the true ordered off-diagonal pair density, with the
relative phase \(e^{id(\arg B_i-\arg B_j)}\), summed over
all ordered distinct sign classes and with respect to
\(\dd u\dd v\) on \(X\), is
\begin{equation}\label{eq:pairdensity}
       24\cos(d\phi(t,s))\,\frac{\one_\Omega(t,s)}{J(t,s)} .
\end{equation}
The unphased density is the same formula with \(d=0\).
\end{lemma}
\begin{proof}
First fix two representatives differing in the sign of a
single input vector. Relabel that vector as the first one and
use it to anchor the global rotation. The remaining relative
angles can then be taken on a full torus, say \(x,y\) modulo
\(2\pi\). Put \(u=(x+y)/2,\ v=(x-y)/2\).
The two sign sums are
\[
 B_+=1+2e^{iu}\cos v,\qquad
 B_-=-1+2e^{iu}\cos v .
\]
Squaring gives
\[
 t+s=2+8\cos^2v,\qquad t-s=8\cos u\cos v.
\]
In particular \(2<t+s<10\) and
\((t-s)^2<8(t+s-2)\) describe the open regular image.
The latter inequality is equivalent to \(P(t,s)>0\);
indeed \(P=8(t+s-2)-(t-s)^2\).
Conversely, those inequalities determine
\(\cos^2v=(t+s-2)/8\in(0,1)\), and
\(\cos u=(t-s)/(8\cos v)\in(-1,1)\), so they
parametrize exactly the regular image with \(t,s>0\).
The remaining sign sums, after simultaneous reversal where
needed, are \(1\pm2ie^{iu}\sin v\).
Their squared radii have total \(2+8\sin^2v=12-t-s\),
and the square of their difference is
\[
 64\sin^2v\sin^2u
   =\frac{(10-t-s)P(t,s)}{t+s-2}.
\]
This gives the formula for \(b,c\), and \eqref{eq:pairW}
is determined by the four squared radii. It is thus common
to all preimages of \((t,s)\).

Differentiating the pair of expressions for \(t+s,t-s\)
gives determinant of magnitude
\(128\cos^2v\,|\sin u\sin v|\).
The linear map from \((t+s,t-s)\) to \((t,s)\) has
determinant of modulus \(1/2\). Therefore
\[
 \left|\frac{\partial(t,s)}{\partial(u,v)}\right|
   =64\cos^2v|\sin u\sin v| .
\]
Its square equals
\((t+s-2)(10-t-s)P(t,s)=J^2\);
indeed the three factors on the right are
\(8\cos^2v,\ 8\sin^2v,\ 64\cos^2v\sin^2u\).
Since \((u,v)\mapsto(x,y)=(u+v,u-v)\) has determinant
of modulus two, the absolute Jacobian for \((x,y)\)
is \(J/2\).

For a regular interior image, the equation for \(\cos^2v\)
gives four \(v\)'s modulo \(2\pi\); for each there are two
\(u\)'s solving the equation for \(\cos u\). This gives
eight preimages in the full \((u,v)\)-torus; the two-fold
torus map \((u,v)\mapsto(x,y)\) identifies them in pairs.
Thus the full relative \((x,y)\)-torus has four regular
preimages, each of density \(2/J\).
The dot product of the actual two sign vectors is
\[
 \Rea(B_+\overline{B_-})
      =4\cos^2v-1=(t+s-4)/2.
\]
Dividing by their positive lengths \(\sqrt t,\sqrt s\)
gives the cosine \(\cos\phi\) in \eqref{eq:pairdata}.
Reflection on the full torus exchanges the angle difference
with its negative, giving equal-weight conjugate phases.
Their total weighted contribution is therefore \(8\cos(d\phi)/J\). The unsigned density is the coarea pushforward of a finite measure on the torus; its integral is finite, including at the boundary of the image, and the signed density has absolute value bounded by that unsigned density. This justifies the interchange for bounded tests without requiring a pointwise assertion about the type of all boundary singularities.
Any simultaneous sign reversal used to choose the pair
representatives shifts the angle by an integer multiple
of \(\pi\), with no effect for even \(d\).

In the original projective relative domain \(X\), first
sum over the four sign choices for the first channel.
That sign sum extends the two relative angles exactly
to their full torus \(0\le x,y<2\pi\), without changing
Lebesgue integration. For each first channel there are
three other classes, corresponding to flips of each of
the anchored or two unanchored vectors, up to simultaneous
reversal. Relabeling and reanchoring shows that each relative
pair has the full-torus density just computed; these coordinate
changes preserve the relative angular measure, and the phase is
invariant under common rotation (and under the even-charge
sign shifts). Hence the total is \(3\cdot8\cos(d\phi)/J\).
The exceptional sets of vanishing \(\cos v,\sin v,\sin u\)
or zero pair radii are null in the angular domain.
Apply coarea on their regular complement, yielding the
density almost everywhere. This proves \eqref{eq:pairdensity}.
\end{proof}

Let \(g=\sqrt W F_d\). On the positive retained radial
interval \(1<t<T\), define the receiver
\begin{equation}\label{eq:U}
 U_d g(t)=\sqrt{t-1}\sum_i H_{i,d}(g/\sqrt W)(t).
\end{equation}
Because \(W\) can approach zero, it is useful to first define
its adjoint on bounded radial tests compactly supported away
from \(t=1\) and then prove boundedness.
Formula \eqref{eq:reduced} becomes
\begin{equation}\label{eq:reduceU}
 \frac{\mathcal Q(f_d)}{4\pi}\ge\norm g_2^2-\norm{U_dg}_2^2 .
\end{equation}

\begin{proposition}\label{prop:Gram}
On the dense radial test space the Gram form of \eqref{eq:U}
has diagonal multiplication and symmetric real off-diagonal
kernel given by
\begin{equation}\label{eq:Gram}
 \begin{split}
 \mathsf A_d&=M_a+C_d,\\
 a(t)&=8(t-1)\int_{\Omega(t,\cdot)}
                               \frac{\dd s}{W(t,s)J(t,s)},\\
 C_d(t,s)&=
    \frac{24\sqrt{(t-1)(s-1)}\cos(d\phi(t,s))}
                    {W(t,s)J(t,s)}\one_\Omega(t,s),
                      \qquad 1<t,s<T .
 \end{split}
\end{equation}
The diagonal integral can equivalently be evaluated on
\(0<s\le T\) only, with its exact multiplicity
\begin{equation}\label{eq:diagmult}
 a(t)=8(t-1)\int_{\Omega(t,\cdot)\cap\{0<s\le T\}}
   \frac{1+\one_{\{\max(t,s,b,c)>T\}}/2}{W(t,s)J(t,s)}\dd s .
\end{equation}
\end{proposition}
\begin{proof}
Pairing \eqref{eq:U} with a radial test \(u\) gives the
adjoint expression
\[
 (U_d^*u)(x,y)= W(x,y)^{-1/2}
       \sum_{i:1<a_i<T} e^{id\arg B_i}\sqrt{a_i-1}\,u(a_i).
\]
It is well-defined a.e. because \(W>0\) a.e.
For bounded tests supported away from \(1\), the quotient
\((a_i-1)/W\) is bounded wherever the term is active,
using \eqref{eq:Wpositive} and the positive lower bound
for \(p(a_i)\). Thus the adjoint belongs to \(L^2(X)\).
Expand \(\norm{U_d^*u}_2^2\) using the exact four-term sum.
For distinct channels \(i,j\), the coarea contribution of
their weighted pair is precisely Lemma~\ref{lem:pair}
multiplied by
\(\sqrt{(t-1)(s-1)}/W(t,s)\).
This gives \(C_d\) in \eqref{eq:Gram}.
For equal channels, the term is a multiplication form in
\(|u(t)|^2(t-1)\) obtained by pushing forward
\(\sum_i W^{-1}\dd u\dd v\) by \(a_i\).
Integrate the raw unphased ordered pair density
\(24/(WJ)\) in the other radius \(s\).
Each first channel appears three times, once for each distinct
second channel; dividing that marginal by three yields
the coefficient \(8\) in the diagonal expression.

If a shape with first radius \(1<t<T\) has no high channel,
all its other three radii are retained upon imposing \(s\le T\).
If it has a high channel, exactly one of its other three
is above \(T\) and the remaining two have \(s\le T\).
Thus restricting the marginal to \(s\le T\) requires
a multiplicative correction \(3/2\) on such shapes and
\(1\) on all other shapes. The condition of a high channel
is reconstructed from \(t,s,b,c\); it is the same on all
regular preimages. This proves \eqref{eq:diagmult}.
No correction is applied to the off-diagonal kernel: each ordered distinct retained pair already occurs with its exact pairwise coarea multiplicity, while the diagonal marginal counts one retained first channel via its two or three admissible partners.
\end{proof}

\section{Schur rows and the analytic singular tail}
\label{sec:tail}
Set \(x=t-1\), \(y=s-1\). Use the baseline weight
\[
 \lambda(x)=\max(1,(10x)^{-1/2}),\qquad
 h(t)=\sqrt{x}\,p(t)\lambda(x),\qquad 1<t<T .
\]
Sometimes the weight will be multiplied by a fixed positive
piecewise-linear function \(B(x)\).
For a positive test weight \(h\), set
\(R_d(t)=h(t)^{-1}\int_{1}^{T}|C_d(t,s)|h(s)\dd s\).

\begin{lemma}\label{lem:Schur}
For the real symmetric kernel \(C_d(t,s)\), let \(h>0\) be measurable and finite a.e. A uniform bound \(a(t)+R_d(t)\le L\) almost everywhere implies
that the adjoint defined above extends boundedly to
\(L^2(1,T)\), with \(U_dU_d^*=\mathsf A_d\) on the true
Hilbert space. If that bound holds for the entire row, then
\(\norm{U_d}^2\le L\).
\end{lemma}
\begin{proof}
For any scalar test \(u\), the elementary inequality
\[
 2|u(t)||u(s)|\le
   |u(t)|^2\frac{h(s)}{h(t)}
       +|u(s)|^2\frac{h(t)}{h(s)}
\]
follows by taking the square of the difference
\(|u(t)|\sqrt{h(s)/h(t)}-|u(s)|\sqrt{h(t)/h(s)}\).
Integrate against the symmetric nonnegative kernel \(|C_d|\)
and use symmetry between \(t,s\). Then
\[
 \langle C_du,u\rangle\le\int_1^T R_d(t)|u(t)|^2\dd t .
\]
The same calculation ensures absolute integrability of the
off-diagonal form on the dense bounded radial tests.
By Proposition~\ref{prop:Gram},
\(\norm{U_d^*u}^2\le\int(a+R_d)|u|^2\le L\norm u^2\).
The adjoint thus extends continuously to all radial
\(L^2\) and has a bounded Hilbert-space adjoint \(U_d\).
The resulting Gram is exactly the extension of that
coarea form. For \(g=\sqrt W F_d\), pairing against the
dense radial tests identifies the expression \eqref{eq:U}
with the Hilbert adjoint by the actual coarea identity.
In particular \eqref{eq:reduceU} is justified on the
full charge space. Taking the norm of the adjoint gives
\(\norm{U_d}^2\le L\).
\end{proof}

\subsection*{A rational half-angle variable}
Write \(v=t+s-2=x+y\), and
\begin{equation}\label{eq:v0v1}
 v_0=2(\sqrt{1+x}-1)^2,\qquad v_1=2(\sqrt{1+x}+1)^2 .
\end{equation}
Then by \eqref{eq:pairdata}
\[
 P=8v-(2x-v)^2=(v-v_0)(v_1-v),\qquad
 J^2=v(8-v)(v-v_0)(v_1-v).
\]
For \(t>1\) and \(0<x<15/2\), the radial pair interval is
\(v_0<v<8<v_1\). The other two squared radii can be written
\begin{equation}\label{eq:bcv}
 b-1=\tfrac12(8-v+D'),\quad c-1=\tfrac12(8-v-D'),
       \qquad D'=\sqrt{(8-v)(v-v_0)(v_1-v)/v}.
\end{equation}
For the interval computations use
\begin{equation}\label{eq:tau}
 z(\tau)=\frac{4\tau^2}{(1+\tau^2)^2},\qquad
 v=v_0+(8-v_0)z(\tau),\qquad 0\le\tau\le1.
\end{equation}
This is the substitution \(z=\sin^2\vartheta\) with
\(\tau=\tan(\vartheta/2)\), \(0\le\vartheta\le\pi/2\).
Direct differentiation gives
\[
 \frac{\dd v}{\dd\tau}
      =\frac{4\sqrt{(v-v_0)(8-v)}}{1+\tau^2},
 \qquad
 \frac{\dd v}{J}=
         \frac{4\,\dd\tau}{(1+\tau^2)\sqrt{v(v_1-v)}} .
\]
Thus both endpoint factors in the Jacobian cancel exactly.
The resulting integrands will be enclosed on the full
\(\tau\)-interval, not at finitely many quadrature points.

For a given positive spline \(B(x)\), define
\(\lambda_B(x)=\lambda(x)B(x)\), with \(B=1\) in the
baseline case. Put
\[
 g_x(\tau)=\frac{4}{(1+\tau^2)\sqrt{v(v_1-v)}W(t,s)},\quad
 m_D=\one_{\{\max(t,s,b,c)>T\}},\quad A_y=yp(1+y).
\]
Using \eqref{eq:diagmult}, \eqref{eq:Gram},
and \(h(t)=\sqrt x\,p(1+x)\lambda_B(x)\) gives the following
exact expression:
\begin{equation}\label{eq:row}
 \begin{split}
 D_x(\tau)&=\one_{\{y\le15/2\}}\,g_x(\tau)\,
                              8x(1+m_D/2),\\
 O_x(\tau)&=\one_{\{0<y\le15/2\}}\,g_x(\tau)\,
                     \frac{24 A_y\lambda_B(y)}
                                   {p(1+x)\lambda_B(x)},\\
 a(t)+R_d(t)&=\int_0^1
             [D_x(\tau)+O_x(\tau)|\cos(d\phi_x(\tau))|]\dd\tau .
 \end{split}
\end{equation}
Both \(D_x,O_x\) are nonnegative. In particular the
\(3/2\) correction belongs exclusively to the diagonal term,
and the off-diagonal term is activated only for positive
retained \(s\). The phase obeys
\(\cos\phi_x=(x+y-2)/(2\sqrt{(1+x)(1+y)})\).

We next handle \(0<x\le2^{-128}\) analytically, including
all charges, irrespective of their size.

\begin{proposition}\label{prop:tail}
With the baseline weight,
\begin{equation}\label{eq:tail}
 a(t)+R_d(t)\le \frac{33}{L}+442\sqrt x+54x+16xL<\frac25,
 \qquad L=\log(1/x),\quad 0<x\le2^{-128}.
\end{equation}
If \(B(y)/B(x)\le3\) throughout \(0<y\le15/2\) for these
small \(x\), the analogous bound is
\begin{equation}\label{eq:tailSpline}
 a(t)+R_d(t)
   \le\frac{45}{L}+1242\sqrt x+54x+16xL<\frac35.
\end{equation}
\end{proposition}
\begin{proof}
Use the variable \(v\) above; by rationalizing
\(\sqrt{1+x}-1=x/(\sqrt{1+x}+1)\) one obtains
\[
 x^2/3\le v_0\le x^2/2,\qquad v_1-8\ge2x .
\]
For the first inequality the denominator
\((\sqrt{1+x}+1)^2\le6\) in this \(x\)-range;
for the second, \(v_1=2(2+x+2\sqrt{1+x})\ge8+2x\).
When the second radius is retained, \(v\le15/2+x\);
when it is also positive, \(v>x\).

\smallskip
\emph{The removed-high region.}
Suppose there is a deleted high channel, and put
\(q=9-\max_i a_i\in[0,1/2)\).
On a regular shape \(q>0\); \(q=0\) belongs only to a
null projectively coincident set by Lemma~\ref{lem:W}.
The three other displacements \(a_i-1\) sum to \(q\).
If none is negative, each of their magnitudes is bounded
by \(q\), and one is at least \(q/3\).
If one is negative, its radius is \(r_-<1\), and each
other radius is at least \(2-r_-\).
Thus each remaining positive displacement is at least
\(|a_--1|\) because
\[
 (2-r_-)^2-1-(1-r_-^2)=2(1-r_-)^2\ge0.
\]
Writing the two positive displacements as \(P_1,P_2\)
and negative magnitude as \(N_-\), their sum relation
is \(P_1+P_2-N_-=q\), with \(P_j\ge N_-\).
This again implies each magnitude at most \(q\) and
one positive displacement at least \(q/3\).

For \(0<w\le1/2\) put \(r=\sqrt{1+w}\). The complementary
parameter of \eqref{eq:rho} is
\[
 \eta=\frac{(r-1)^3(r+3)}{16r}\le\frac{w^3}{32},
\]
as \(r-1=w/(r+1)\le w/2\) and \((r+3)/(16r)\le1/4\).
By \eqref{eq:Keta},
\[
 K(1-\eta)\ge\int_0^1\frac{\dd z}{\sqrt{z^2+\eta}}
   =\operatorname{arsinh}(1/\sqrt\eta)
   \ge\tfrac12\log(1/\eta).
\]
Since \(r\le\sqrt{3/2}\) implies \(2/\sqrt r\ge9/5\),
the formula \(p(1+w)=2K(1-\eta)/\sqrt r\) yields
\begin{equation}\label{eq:plow}
 p(1+w)\ge(27/10)\log(1/w).
\end{equation}
Apply \eqref{eq:Wpositive} to a retained positive displacement
\(w\in[q/3,q]\), using \eqref{eq:plow} and \(w\le q\):
\[
 W\ge \frac9{10} w\frac{27}{10}\log(1/w)
       \ge\frac34 q\log(1/q).
\]

If both first and second radial channels are retained,
\(|x|,|y|\le q\) and \(0<v=x+y\le2q<1\).
The high radius must be \(b\) from \eqref{eq:bcv}, and
rationalizing \(q=9-b=(8+v-D')/2\) gives
\begin{equation}\label{eq:qformula}
 q=\frac{24v+v^2+(8-v)(2x-v)^2/v}
          {2(8+v+D')}
       \ge\frac7{18}(v+x^2/v).
\end{equation}
Indeed \(2(8+v+D')\le36\) for \(v\le1\),
as \(D'\le8\).
The numerator is bounded below by
\(24v+7(2x-v)^2/v\), which is at least
\(14(v+x^2/v)\) because their difference multiplied by \(v\)
is \(17v^2-28xv+14x^2\), a positive quadratic for \(v,x>0\)
(for each fixed \(x>0\), its discriminant in \(v\) is \((-28x)^2-4\cdot17\cdot14x^2
=-168x^2\)).
Let \(h_0=v+x^2/v\); then \(h_0\le9/7\).
We claim \(q\log(1/q)\ge(7/18)h_0\log(2/h_0)\).
If \((7/18)h_0\le1/4\), the concave function
\(q\mapsto q\log(1/q)\) has its minimum on
\([(7/18)h_0,1/2]\) at the left endpoint or at \(1/2\);
its left endpoint is at most its value at \(1/4\)
(which equals its value at \(1/2\)).
The log at the left endpoint is at least
\(\log(2/h_0)\). If \((7/18)h_0>1/4\), the minimum
on \([1/4,1/2]\) is \((1/2)\log2\).
The function \(z\log(2/z)\) is at most \(2/e\)
for \(z>0\), by differentiation, and
\((1/2)\log2>7/(9e)\). This proves the claim.
Combining with the preceding lower bound on \(W\) yields
\begin{equation}\label{eq:Wtail}
 W\ge\frac7{24}h_0\log(2/h_0)
 \quad\text{on the removed-high region with both radii retained}.
\end{equation}

\smallskip
\emph{Diagonal contribution.}
Split \(a(t)=a_D(t)+a_G(t)\) according to whether a
high radius was removed or not. On the region \(D\) of a
removed high channel, \eqref{eq:diagmult} gives an upper
integrand \(12x/(WJ)\) for \(v_0\le v\le1\).
Since
\(J=\sqrt{v(v-v_0)(8-v)(v_1-v)}\)
and each of the last two factors is at least seven,
\(J\ge7\sqrt{v(v-v_0)}\).
For \(v_0\le v\le2v_0\), the bound \(v_0\le x^2/2\)
gives \(h_0\ge1\), and on \(D\) one has
\(\log(2/h_0)\ge\log(14/9)>2/5\) because \(h_0\le9/7\).
Then \eqref{eq:Wtail} gives \(W\ge7/60\).
As \(v\ge v_0\),
\[
 \int_{v_0}^{2v_0}\frac{\dd v}{\sqrt{v(v-v_0)}}
 \le v_0^{-1/2}\int_0^{v_0}\frac{\dd w}{\sqrt w}=2.
\]
This initial contribution is at most \(30x\).

For \(v\ge2v_0\) one has \(J\ge7v/\sqrt2\).
Combining with \eqref{eq:Wtail} and substituting \(w=v/x\)
gives an upper for the remaining contribution,
\[
 \frac{288\sqrt2}{49}\int_{D\ {\rm portion}}
     \frac{\dd w}{(1+w^2)\log(2/[x(w+1/w)])}.
\]
For \(\sqrt x\le w\le1/\sqrt x\) the logarithm is
at least \(L/2\), since \(x(w+1/w)\le2\sqrt x\).
Thus the integral on that part is bounded by
\((2/L)\int_0^\infty (1+w^2)^{-1}\dd w=\pi/L\).
Outside that range the logarithm is at least \(2/5\)
on \(D\), and each tail integral of \((1+w^2)^{-1}\)
is at most \(\sqrt x\) (use \(1\) below \(\sqrt x\)
and \(w^{-2}\) above \(1/\sqrt x\)).
Using \(\sqrt2<10/7,\pi<22/7\) gives
\begin{equation}\label{eq:diagD}
 a_D(t)\le30x+27/L+42\sqrt x.
\end{equation}

In the complementary region \(W=M>1\), and we may
integrate the whole range \(v_0\le v\le8\), obtaining
\[
 a_G(t)\le8x\int_{v_0}^8\frac{\dd v}{J}.
\]
For \(v\le4\), \(J\ge4\sqrt{v(v-v_0)}\).
Splitting at \(2v_0\) and integrating \(v^{-1}\) on
the second part bounds this by
\(\tfrac14(2+\sqrt2\log(6/x^2))\), since \(v_0\ge x^2/3\).
For \(v\ge4\), \(J\ge3\sqrt{(8-v)(8-v+2x)}\).
Put \(w=8-v\) and split at \(w=2x\);
on the initial part bound the denominator from below by
\(\sqrt{2xw}\), and beyond by \(w\).
The integral is then at most
\(\tfrac13(2+\log(2/x))\).
The sum of these two bounds is at most \(3+2L\), so
\begin{equation}\label{eq:diagG}
 a_G(t)\le8x(3+2L).
\end{equation}

\smallskip
\emph{Off-diagonal contribution.}
For the baseline \(h\), the exact row expression and
\eqref{eq:Wpositive} give, using \(|\cos(d\phi)|\le1\),
\[
 R_d(t)\le\frac{80/3}{p(t)}
       \int_x^{7.5+x}
       \frac{\sqrt{x/(v-x)}+\sqrt{10x}}{J}\dd v.
\]
Indeed \((s-1)p(s)/W\le10/9\), and
\(\lambda(y)/\lambda(x)\le\sqrt{x/y}+\sqrt{10x}\)
when \(x\) is in the stated small interval.
On \(x\le v\le1\), \(\sqrt{v(v-v_0)}\ge
v\sqrt{1-x/2}\), and the two remaining factors of
\(J\) are at least seven. Hence \(J\ge6v\).
The integral of \(\sqrt{x/(v-x)}/v\) on that range is
at most \(\pi\), using the substitution \(w=(v-x)/x\)
and extending
\(\int_0^{1/x-1} w^{-1/2}/(1+w)\dd w\) to
\([0,\infty)\). The integral of the constant numerator
\(\sqrt{10x}\) divided by \(v\) contributes
\(\sqrt{10x}L\).
On \(1\le v\le7.5+x\), the two last factors of \(J\)
are at least \(0.49\) and
\(\sqrt{v(v-v_0)}\ge0.99v\); consequently
\(J\ge(2/5)v\).
Here the numerator is at most \(5\sqrt x\).
The corresponding integral of the quotient is bounded
by \(40\sqrt x\).
Divide by \(p(t)=p(1+x)\ge(27/10)L\) from \eqref{eq:plow}.
The resulting upper bound, using \(L\ge128\log 2>2\), is
\begin{equation}\label{eq:offtail}
 R_d(t)\le 6/L+400\sqrt x.
\end{equation}
The coefficient of \(1/L\) is at most \((800/81)(\pi/6)<6\). The remaining terms contribute at most \((800/81)(\sqrt{10}/6+40/L)\sqrt x<203\sqrt x<400\sqrt x\), since \(L>2\).

Adding \eqref{eq:diagD}, \eqref{eq:diagG} and
\eqref{eq:offtail} gives the first upper in \eqref{eq:tail}.
On \(0<x\le2^{-128}\) we have
\(L\ge128\log2>256/3\).
The terms in \(x,\sqrt x,xL\) are increasing with \(x\)
on this region, the last because
\((x\log(1/x))'=L-1>0\).
Their values at \(2^{-128}\), using \(\log2<1\),
give an explicit strictly negligible error:
\[
 \frac{33}{256/3}
       +442\cdot2^{-64}+(54+16\cdot128)2^{-128}<\frac25.
\]
This proves \eqref{eq:tail}.
Multiplication of the weight by \(B\) does not change either
diagonal term. It increases the off-diagonal bound by at
most a factor of three under the stated assumption on
\(B(y)/B(x)\). Replacing \eqref{eq:offtail} accordingly
gives the bound \eqref{eq:tailSpline}, strictly below
\(3/5\) by the same elementary estimate with coefficients
45 and 1242 in place of 33 and 442.
\end{proof}

\subsection*{The small argument upper envelope}
For the interval integrations we also need a uniform elementary
upper bound across the elliptic singularity at \(t=1\).

\begin{lemma}\label{lem:Aenvelope}
For \(0<|w|\le1/2\),
\begin{equation}\label{eq:Aenvelope}
 p(1+w)\le20\log(2/|w|).
\end{equation}
In particular \(A(1+w)\) extends continuously across zero
displacement \(w=0\). For \(0<w\le1/10\),
\begin{equation}\label{eq:boost}
 A(1+w)\lambda(w)\le20\sqrt{w/10}\log(2/w).
\end{equation}
The latter upper function increases on \(0<w\le1/8\).
\end{lemma}
\begin{proof}
Write \(r=\sqrt{1+w}\). For positive \(w\) the complementary
parameter is
\(\eta=(r-1)^3(r+3)/(16r)\), whereas for negative \(w\)
it is
\(\eta=(1-r)^3(r+3)/[(r+1)^3(3-r)]\).
Using \(|r-1|=|w|/(1+r)\), \(1+r\le9/4\) on the
positive side, \((r+3)/(16r)\ge1/5\) there, and
\(1+r\le2,\ r+3\ge3,\ 3-r\le3\) on the negative side,
both formulas give \(\eta\ge |w|^3/64\).
The prefactor of \(K(1-\eta)\) in \(p(1+w)\) is at most
\(3\) on both sides by \eqref{eq:rho}.
In \eqref{eq:Keta}, split the integral at \(z=1/2\).
On the first part,
\[
 \int_0^{1/2}\frac{\dd z}
 {\sqrt{1-z^2}\sqrt{z^2+\eta(1-z^2)}}
 \le\frac2{\sqrt3}\operatorname{arsinh}(1/\sqrt{3\eta})
 \le\frac2{\sqrt3}\log(3/\sqrt\eta).
\]
The last inequality uses
\(\operatorname{arsinh}a=\log(a+\sqrt{1+a^2})\)
and \(0<\eta\le1\).
On \(z\ge1/2\), use
\((z^2+\eta(1-z^2))^{-1/2}\le2\), giving an integral at
most \(2\pi/3\).
Thus
\[
 p(1+w)\le
 4\log3+2\log(1/\eta)+2\pi
 \le 6\log(1/|w|)+4\log3+2\log64+2\pi .
\]
Here \(3(2/\sqrt3)<4\), so we used \(4\) for the log
factor. Using \(\log3<6/5\), \(2/3<\log2<3/4\),
\(2\pi<7\), and \(\log(1/|w|)\ge\log2\), the right
side is bounded by \(20\log(2/|w|)\). This proves
\eqref{eq:Aenvelope}. Since \(A(1+w)=wp(1+w)\), it
tends to zero as \(w\to0\). On \(0<w\le1/10\),
\(\lambda(w)=1/\sqrt{10w}\), proving \eqref{eq:boost}.
The derivative of \(\sqrt w\log(2/w)\) is
\(\frac{1}{2\sqrt w}(\log(2/w)-2)>0\) on \(w\le1/8\).
Thus its maximum over a small interval starting at zero
occurs at its upper endpoint.
\end{proof}

\section{Interval-arithmetic validation of radial rows}
\label{sec:interval}
The analytic tail is common to all charges. For the compact
remainder of the row interval, the proof uses actual interval
products in \((x,\tau)\) applied to \eqref{eq:row}. We describe
the enclosure rules, since the resulting inequalities are
not pointwise numerical samples or estimates of finite
Fourier eigenvalues. The computer-assisted inequalities below use the supplied \texttt{M39-portable-proof.zip}, containing the component sources and original frozen records bound by \texttt{freeze-manifest.tsv}. The original records report the complete computations; the current manuscript audit checks their hashes, coverage and recorded strict inequalities, not a fresh full recomputation. The arithmetic rules below specify the required outward bounds and compiler conditions.

\subsection*{Elementary outward arithmetic}
All represented endpoints are IEEE 754 binary64 real numbers.
The compiler is required to use round-to-nearest, no excess
evaluation precision, no fast-math transformations, no
floating-point contraction of products and sums, and
correct subnormal behavior. The executable checks the relevant format and rounding preconditions. The archived interval constructors check endpoint order and the domain gates check positive square roots and nonzero divisors. Final row acceptance uses a strict comparison against a finite upper target; NaN and positive infinity cannot pass that comparison. The actual row upper expressions are bounds for sums of nonnegative terms. These checks should not be described as a universal per-operation finiteness assertion: the archived source does not contain such an assertion at every intermediate operation.

Write \(\operatorname{down}(z),\operatorname{up}(z)\)
for the adjacent representable values below and above
a rounded result \(z\). If \(z=\operatorname{fl}(a\circ b)\)
for exact represented reals \(a,b\), \(\circ\in
\{+,-,\times,/\}\), then
\[
 \operatorname{down}(z)\le a\circ b\le\operatorname{up}(z)
\]
whenever the operation has a defined finite real result.
This follows from round-to-nearest: the result lies between
the two neighbors of the rounded value.
Thus an interval sum or difference uses its appropriate
endpoints and outward expansion, and an interval product
uses the smallest and largest products of all four endpoint
pairs, each expanded outward. For division the divisor
interval is separated from zero, and the reciprocal is
enclosed by inverse endpoints before multiplication.
The computed lower and upper bounds may be wider than
necessary but enclose the exact real operation.
When a later formula uses a reciprocal or root, the
appropriate domain gate must be verified before using it.

For a nonnegative interval argument, square-root enclosure
in the code does not rely on an assumed accuracy of a library
root estimate. It starts from approximate adjacent candidates,
and verifies by outward-rounded squares that the selected
lower candidate has square at most the true lower input
endpoint and the upper candidate has square at least the
true upper input endpoint. Candidates are decreased/increased
until these tests prove the desired inequalities.
For extremely small represented values, an even exponent
power-of-two scaling brings the square check into a safe
normal range; scaling back is exact or outward.
Monotonicity of the square root then proves the enclosure.
The exact mathematical \(\pi\) lies in the interval used in
the code, with room for the endpoints' binary rounding.
In the exact supplementary regression this is proved by the
Machin identity
\[
 \pi=16\arctan(1/5)-4\arctan(1/239)
\]
and the alternating rational series of arctangent through
30 and 12 terms, respectively; the alternating remainder
lies between zero and the next omitted term.
The resulting rational bounds lie strictly within the
decimal endpoints \(3.14159265358979,3.14159265358980\),
with an additional two-unit rounding margin, as checked
there. Such bounds are propagated through all occurrences
of \(\pi\) using intervals.

\subsection*{Positive elliptic intervals and sign gates}
The elliptic identity
\[
 K(1-\eta)=\frac{\pi}{2\AGM(1,\sqrt\eta)}\quad(0<\eta\le1)
\]
is used with the standard arithmetic--geometric mean iteration.
Starting from \(a_0=1,b_0=\sqrt\eta\), put
\(a_{n+1}=(a_n+b_n)/2,\ b_{n+1}=\sqrt{a_nb_n}\).
Then \(a_n\) decreases, \(b_n\) increases, and both converge
to the common AGM. Thus \(b_n\le\AGM\le a_n\) at every
finite step. Directed interval arithmetic on these recurrences
gives a rigorously enclosing value of \(K(1-\eta)\), no
matter when the solver stops, by inverting the enclosing
positive endpoints. Monotonicity of \(K(1-\eta)\) in
\(\eta\) gives an interval enclosure on any positive
\(\eta\)-interval from its extreme endpoints.
For efficiency some versions use a directed dyadic mantissa
grid: round the positive input endpoints outward to neighboring
grid values, compute their enclosing AGM values and cache
them. Monotonicity is preserved as the grid goes outward;
there is no assumed interpolation error. Exceptionally small
parameters use the point AGM enclosure directly.

Use the complementary parameters factored in
Lemmas~\ref{lem:reflect} and \ref{lem:Aenvelope}, with
\(|r-1|=|w|/(1+r)\); this avoids catastrophic subtraction
in the formula near \(w=0\).
For a positive interval of displacements \(w=t-1\) use
monotonicity of \(A(1+w)\), from Lemma~\ref{lem:reflect},
to evaluate it at enclosing endpoints.
For negative or sign-changing intervals the absolute negative
part is bounded by \(11/10\) times the reflected positive
weight from \eqref{eq:reflect}.
On intervals meeting zero, the small-displacement envelope
\eqref{eq:Aenvelope} bounds \(A\); for the positive
boosted numerator use \eqref{eq:boost}, together with the
ordinary monotone bound on the remaining positive part
where \(\lambda=1\). No singular elliptic function needs
to be evaluated at displacement zero. For small \(w>0\),
the auxiliary logarithm can be bounded using its exact
binary exponent: if \(w=f2^e,\ 1/2\le f<1\), then
\(\log(2/w)\le(2-e)\log2\le2-e\) when \(e\le1\).
This is sufficient for the very small inputs using that route.
An additional fixed spline \(B\) is enclosed by the hull of its
two endpoint values and the values at all knots within the
interval, justified because it is linear between knots.
For a small interval reaching zero the envelope in
\eqref{eq:boost} can be multiplied by the maximum of the
actual positive spline, giving a bound for the full interval.

For the geometric variables, all formulas
\eqref{eq:v0v1}--\eqref{eq:row} are evaluated as true
interval expressions. In particular \(D'\) in
\eqref{eq:bcv} is expressed with factored nonnegative
quantities, and the following equivalent cancellation-resistant
rational formulas are used:
\begin{equation}\label{eq:rationalbc}
 \begin{split}
 b-1&=(8-v+D')/2,\\
 c-1&=(8-v-D')/2
       =\frac{2x(x-v)(8-v)}{v(8-v+D')},\\
 9-b&=\frac{24v+v^2+(8-v)(2x-v)^2/v}
                        {2(8+v+D')}.
 \end{split}
\end{equation}
The second equality follows by multiplying
\(8-v-D'\) by \(8-v+D'\) and using
\(D'^2=(8-v)P/v\). Namely
\[
 (8-v)^2-D'^2
 =(8-v)\bigl(8-v-P/v\bigr)
 =\frac{4x(x-v)(8-v)}v .
\]
The last identity was already used in \eqref{eq:qformula}
and follows by rationalizing \(8+v-D'\).
Use a rationalized formula only on an interval where its
denominator has strictly positive lower bound; otherwise its
original equivalent is retained. Intersections of two
valid interval enclosures of the same value remain valid.

There is one branch with no high-radius deletion and one with
deletion of \(b\) when both \(t,s\) are retained.
If an interval does not decide whether the high threshold is met,
the bounds for \(W\) and the diagonal factor
\(1+m_D/2\) are made separately on both possible branches.
Each branch can be omitted only when its actual geometric
conditions are rigorously excluded by the interval or the
proved displacement bounds in the removed-high region.
On the no-deletion branch, \(W=M>1\); on the removal branch,
\eqref{eq:Wpositive} provides \(W\ge (9/10)A(t)>0\).
The latter follows at every actual positive \(x=t-1\),
so a positive lower endpoint for \(A(t)\) on the interval
supplies a legitimate positive denominator even if the
computed uncoupled interval sum for \(W\) is too loose.
When a branch's computed upper \(W\) contradicts that lower
bound, that branch cannot occur. If a cell partly crosses
the bounds of the integration support, the entire cell upper
bounds the active subportion; wholly inactive cells contribute
zero.

\subsection*{Phase enclosures}
For an even charge \(d\neq0\), write
\begin{equation}\label{eq:Cheb}
 q=2\cos^2\phi-1,\qquad \cos(d\phi)=T_{|d|/2}(q),
\end{equation}
where \(T_m(\cos\vartheta)=\cos(m\vartheta)\) is the
Chebyshev polynomial. The recurrence
\(T_0=1,T_1=q,T_{m+1}=2qT_m-T_{m-1}\)
or the doubling recurrence
\[
 T_{2k}=2T_k^2-1,\qquad T_{2k+1}=2T_kT_{k+1}-q,\qquad
 T_{2k+2}=2T_{k+1}^2-1
\]
evaluates it on interval or point inputs.
For actual \(q\in[-1,1]\), all outputs also belong to
\([-1,1]\), so those known bounds may be intersected
with intermediate enclosures.

On \((-1,1)\) its critical points are
\(\cos(j\pi/m)\), \(1\le j<m\), with values \((-1)^j\):
differentiate the identity defining \(T_m\) for
\(0<\vartheta<\pi\).
For an interval \(q\), the maximum and minimum of the
polynomial occur at endpoints or interior critical points.
Consequently a valid enclosure is the hull of certified
endpoint values and the exact critical values whose intervals
may meet the input. In bounding the absolute value only,
one may simply use \(1\) if a critical point can occur.
The critical points for the small named charges have their
elementary exact forms; for larger finite charges the
cosine values of \(j\pi/m\) are enclosed with the alternating
Taylor series on \([0,\pi]\) through the positive term of
index 18 and the next omitted negative term.
For term indices at least one the magnitudes decrease,
since the first such ratio is at most \(\pi^2/12<1\),
and decrease thereafter. Interval evaluation of the finite
sum and the next term therefore gives a sound enclosure.
The sorted critical intervals are verified disjoint.
This phase procedure does not estimate a maximum merely by
values at its endpoints across an untested critical point.

One faster implementation is used only in specified
slabs of the finite batch \(130\le d\le254\).
It uses the exact adjacent binary64 bit ordering to implement
the same outward elementary arithmetic. Positive finite
floating values have increasing consecutive unsigned bit
patterns; negative ones have the reversed order.
Upward neighbor selection is by increment for positive
values and decrement for negative values, with zero and
infinity handled explicitly, and downward selection uses
\(-\operatorname{up}(-x)\). The bit layout is checked by
the code. Sign-separated interval products evaluate the
same extrema as the four-endpoint product rule; for intervals
both crossing zero take the smaller of the two negative
products and larger of the two positive products.
All selected rounded products are expanded outward.
These rules are exact consequences of the IEEE representation.

For this faster code's Chebyshev endpoint values, a scalar
doubling recursion is permitted with an explicit uniform
roundoff bound. On \([-1,1]^2\) the exact coordinate maps
\(2a^2-1,\ 2ab-q,\ 2b^2-1\) have maximum-norm Lipschitz
constant at most \(4\), since
\(|ab-a'b'|\le |a|\,|b-b'|+|b'|\,|a-a'|\le2E\)
for componentwise errors bounded by \(E\).
The same calculation holds for squares. Multiplication
by two is exact, subsequent products have magnitude bounded
by \(2\), and the difference by \(3\); the resulting
binary64 elementary rounding error of each coordinate is
less than \(2^{-50}\).
The implemented clipping to \([-1,1]\) cannot increase
the distance from the exact polynomial value in that interval.
Starting from exact pair \((1,q)\), with recursion depth
at most nine for \(0\le m\le256\), induction gives an
error at most
\[
 2^{-50}(1+4+\cdots+4^8)
       =2^{-50}(4^9-1)/3<2^{-32}.
\]
Thus an upward addition of \(2^{-30}\) to the absolute
computed endpoint bounds the actual absolute value.
Interior critical-point gates remain unchanged; no endpoint
bound is used across an unexcluded extremum.
The supplementary binary64 regression checks the bit
neighbor implementation against the standard adjacent
floating operations and verifies the displayed rational
error inequality.

\subsection*{Full-product integration and acceptance}
On a rectangle consisting of one actual outer \(x\)-interval
and one integration \(\tau\)-interval, the preceding rules
give upper bounds for the two terms of \eqref{eq:row}
on \emph{every} actual point of the product rectangle.
The interval length is multiplied by these upper bounds,
rounded outward, giving an upper integral on the entire
\(\tau\)-cell uniformly for that \(x\)-interval.
The integrals on all \(\tau\)-cells of a covering partition
are added using outward arithmetic. Exact dyadic breakpoints
and midpoints are used, each replaced cell being covered by
its two children. When removing a stored upper contribution
in order to refine it, subtract the exact represented stored
number with outward rounding and add the represented upper
contributions of its children, again outward. Since all
other represented entries remain in the sum, the updated
upper sum still bounds the sum of all current cell upper
values. A target is accepted only if the computed integral
upper is strictly below its rational target (using a downward
enclosure of that target if it is not exactly represented).
Lower enclosures or a chosen width tolerance may guide
refinement but cannot certify a successful strict upper.

Likewise an outer \(x\)-interval not yet proved may be
subdivided into two intervals covering it, with an exactly
represented strictly interior split point. Exhaustive success
of all resulting leaves proves the desired upper for every
point in the parent interval, not a finite sample of its
points. For the basic Schur row certificates the outer
initial partition is the adjacent dyadic slabs
\([2^{-k},2^{1-k}]\), \(k=128,127,\ldots,2\), followed by
\([1/2,15/2]\). For the block certificates it is instead
the 122 dyadic slabs \(k=128,\ldots,7\), followed by the
479 uniform slabs \([i/64,(i+1)/64]\), \(1\le i\le479\).
Each union is exactly the required compact domain
\([2^{-128},15/2]\). The complementary analytic interval is
covered in Proposition~\ref{prop:tail}.

\section{The direct complete row bounds for charges 2, 8 and 12}
\label{sec:direct}
For \(|d|=2\) use the baseline weight and the phase
\(\cos(2\phi)=2\cos^2\phi-1\), so its interval absolute
value is read directly from the polynomial in the actual
pair cosine. Evaluate the row integrand
\eqref{eq:row} with the 128-slab compact partition and
the preceding outward interval procedure.
The supplied source \texttt{M39-charge2-row-certificate/row.cpp}
and its replay accept every one of these adjacent slabs with
strict upper \(199/200\).
The reported largest upper of the complete compact replay is
\(0.9949996822<199/200\); the exact upper is tested before
the printed display. Together with Proposition~\ref{prop:tail}
this proves
\[
 \mathsf A_2\le(199/200)I,\qquad \mathsf A_{-2}\le(199/200)I
\]
on the whole radial Hilbert space by Lemma~\ref{lem:Schur}.
The negative charge has the identical cosine kernel.
Substitution into \eqref{eq:reduceU} gives the whole
charge-sector gap \(1/200\).

For \(|d|=8,12\), the fixed positive spline \(B_d\)
uses the 61 integers of the respective \texttt{weights.hpp}
array, divided by \(256\), at the exact nodes \(x=j/8\),
\(0\le j\le60\). For \(d=8\) the first value is \(249/256\)
and the maximum is \(601/256\); for \(d=12\) they are
\(266/256\) and \(561/256\). The first two nodal values are identical within each array; the respective global minima are \(90/256\) and \(46/256\). For \(0<x\le2^{-128}\) the spline equals its first value, so for every \(y\), \(B_8(y)/B_8(x)\le601/249<3\) and \(B_{12}(y)/B_{12}(x)\le561/266<3\). Only this near-one denominator comparison is needed for \eqref{eq:tailSpline}; a global ratio below 3 for arbitrary \(x,y\) is neither true nor used.
The analytic bound \eqref{eq:tailSpline} applies.
On the compact remainder \eqref{eq:row} with these splines
and the exact \(\cos(d\phi)=T_{d/2}(q)\) is verified by
\texttt{M39-finite-charge-batch/row-batch.cpp}.
The critical points of \(T_4\) in \((-1,1)\) are
\(-1/\sqrt2,0,1/\sqrt2\); for \(T_6\) they are
\(-\sqrt3/2,-1/2,0,1/2,\sqrt3/2\).
Use the unconditional upper \(1\) on intervals possibly
meeting any critical point and an endpoint interval hull
otherwise, as justified above. The full row proof passes
the same 128 adjacent slabs with strict upper \(199/200\)
for each charge. For example the terminal slab has 1718
accepted outer leaves for charge 8 (maximum upper
\(0.99499999949739448\)) and 1571 for charge 12 (maximum
upper \(0.99499999324437327\)).
Thus \(a+R_d\le199/200\) uniformly throughout each of these
four complete positive/negative charge spaces. The Hilbert
adjoint argument and \eqref{eq:reduceU} again give
\(1/200\) as sufficient sector gap.

\section{Signed finite blocks and the full orthogonal complement}
\label{sec:block}
Keep the baseline weight \(h(t)=\sqrt{x}p(t)\lambda(x)\),
where \(\lambda(x)=\max(1,1/\sqrt{10x})\).
Let \(I_i=[i/64,(i+1)/64)\), for \(0\le i<480\), in
the shifted variable \(x=t-1\), and write
\[
 h_i=h\one_{t-1\in I_i},\qquad
 m_i=\int_1^T h_i^2\dd t.
\]
A finite comparison preserving the signs of the original
kernel can bound the whole Gram even when its absolute Schur
row is too large to use directly.

\begin{lemma}\label{lem:block}
Let \(K=(k_{ij})\) be a real symmetric matrix for which the
finite-rank kernel \(C^{\rm step}(t,s)=k_{ij}h(t)h(s)\)
on \(I_i\times I_j\) satisfies
\begin{equation}\label{eq:sign-preserve}
 |C_d-C^{\rm step}|=|C_d|-|C^{\rm step}|
             \quad\text{a.e.}
\end{equation}
Suppose the raw rows satisfy \(a+R_d\le q_i\) a.e. on
each cell. Suppose \(0<m_i^-\le m_i\le m_i^+<\infty\) and
\[
 d_i^+\ge q_i-\sum_j |k_{ij}|m_j^- .
\]
Let \(L\) be a proposed ceiling and \(c_i=L-d_i^+\).
If all \(c_i>0\) and
\begin{equation}\label{eq:matrix}
 S=\operatorname{diag}(c_i/m_i^+)-K\ \succeq\ 0,
\end{equation}
then \(\mathsf A_d\le LI\) on \(L^2(1,T)\).
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:Schur}, the bounded raw rows justify the
bounded adjoint extension in Proposition~\ref{prop:Gram}.
The residual absolute row divided by \(h(t)\), for \(x\in I_i\),
is exactly \(R_d(t)-\sum_j|k_{ij}|m_j\) by
\eqref{eq:sign-preserve}. It is nonnegative and is at most
\(q_i-a(t)-\sum_j|k_{ij}|m_j^-\).
Applying the symmetric weighted Schur estimate to the
residual (initially for compact bounded tests) therefore gives
\[
 \ip{\mathsf A_du}{u}
 \le \sum_i d_i^+\norm{u\one_{t-1\in I_i}}_2^2+v^*Kv,
 \qquad v_i=\int_1^T u(t)h_i(t)\dd t .
\]
The step form is exact, not a discrete approximation to \(u\).
By \eqref{eq:matrix} and the Cauchy--Schwarz inequality
on each disjoint cell,
\[
 v^*Kv\le\sum_i \frac{c_i}{m_i^+}|v_i|^2
   \le\sum_i c_i\norm{u\one_{t-1\in I_i}}_2^2.
\]
Adding proves the desired inequality. In particular this
also estimates functions orthogonal to every \(h_i\);
there is no restriction to the span of the test functions.
\end{proof}

Here is the common coefficient construction. For \(i,j>0\),
partition the product of the two cells into four subrectangles
of side \(1/128\). With \(v=x+y\) and \(P_*=8v-(x-y)^2\),
require the exact support inequalities \(0<v<8,\ P_*>0\)
throughout each subrectangle. On that gate the unsigned
ratio of the kernel to \(h(t)h(s)\) is
\begin{equation}\label{eq:coeff-ratio}
 \frac{24}{WJp(t)p(s)\lambda(x)\lambda(y)},\qquad
 J=\sqrt{v(8-v)P_*}.
\end{equation}
The reconstructed other two radii have shifts
\[
 w_b=\frac{8-v+\sqrt{(8-v)P_*/v}}2,\qquad
 w_c=\frac{8-v-\sqrt{(8-v)P_*/v}}2.
\]
For a lower bound on \eqref{eq:coeff-ratio} use the upper
enclosure of \(M\), since \(0<W\le M\).
If the high-removal gate \(w_b>15/2\) holds throughout,
use the exact smaller denominator weight
\(A(1+x)+A(1+y)+A(1+w_c)\).
Every remaining factor is bounded above using the elliptic
interval rules in Section~\ref{sec:interval}.
In the direct signed constructions, multiply the unsigned
lower endpoint by the lower magnitude of the phase interval
if its sign is determined; require the same sign on all four
subrectangles. Then round the minimum of the four valid
lower magnitudes downward to a multiple of \(2^{-32}\) and
attach the common sign. A failed geometric or sign gate
sets the coefficient to zero; the first cell is also assigned
zero. This constructs the exact pointwise property
\eqref{eq:sign-preserve} for all retained entries.
For the two larger batches store instead a common unsigned
lower endpoint \(k_{ij}^0\) and the hull of the four verified
intervals for \(q=\cos(2\phi)\); apply the critical-point phase
test for a given charge afterward. This is valid because the
common minimum is a lower bound throughout the original
cell product. The matrix \(K\) always keeps the signs;
replacing it by its entrywise absolute value in
\eqref{eq:matrix} would give a different comparison.

\subsection*{Mass bounds}
The mass integrand is
\[
 h(t)^2=\max(x,1/10)p(1+x)^2 .
\]
For every ordinary cell use 256 equal dyadic subdivisions.
The first cell is covered above \(u_0=2^{-128}\) by
\([2^{-k},2^{1-k}]\) for \(k=128,\ldots,7\), each
with 256 subdivisions. Multiplication of lower and upper
integrand intervals by the enclosed length, followed by outward
summation, encloses the mass. The missing first tail uses
\(p(1+x)\le20\log(2/x)\) from Section~\ref{sec:tail}.
With \(L_0=\log(2/u_0)<130\), integration gives
\begin{align*}
 \int_0^{u_0} \log^2(2/x)\dd x
 &=u_0(L_0^2+2L_0+2),\\
 \int_0^{u_0}x\log^2(2/x)\dd x
 &=\tfrac12u_0^2(L_0^2+L_0+\tfrac12).
\end{align*}
For the first, differentiate \(x(\log^2(2/x)+2\log(2/x)+2)\);
for the second use \(x^2/2\) in the integration by parts.
The primitives tend to zero at zero since each power of the
logarithm grows more slowly than every fixed negative power
of \(x\). Hence
\begin{align}
 \int_0^{u_0}h(1+x)^2\dd x
 &\le40u_0(130^2+260+2),\label{eq:hsmall}\\
 \int_0^{u_0}x p(1+x)^2\dd x
 &\le200u_0^2(130^2+130+1).\label{eq:bsmall}
\end{align}
All masses have strictly positive lower bounds in the
computed records; in particular each \(h_i\in L^2\).
The same mass procedure will also apply to fixed spline
multipliers, using their exact endpoint and included-knot hull.

\subsection*{Row ceilings and definite finite matrices}
For each charge use a fixed list \(q_i\) of dyadic rationals
with denominator \(2^{20}\). The compact first 122 dyadic
slabs and the remaining 479 uniform slabs cover the shifted
interval from \(2^{-128}\) to \(15/2\).
The ordinary row proof in Section~\ref{sec:interval}
uses the exact \(D_x,O_x\) integrands with the baseline
weight. Both the raw interval upper sums and every recursive
subdivision cover each full product. The analytic bound
\eqref{eq:tail} handles the remaining tail, and the first
target is verified to exceed \(2/5\).
Acceptance of each raw ceiling depends only on a strict
outward upper sum below the represented target. Thus
Lemma~\ref{lem:block} applies with \(d_i^+\) the upper
endpoint of the outward evaluation of
\(q_i-\sum_j |k_{ij}|m_j^-\).

For completeness, the positivity certificates are
interval versions of symmetric LDL factorization, not
rounding of an approximate eigenvalue. For a real symmetric
matrix \(S\), its left-looking recursion with unit lower
triangular matrix \(L_*\) and diagonal pivots \(p_k^*\) is
\begin{align}
 p_k^*&=S_{kk}-\sum_{\ell<k}(L_*)_{k\ell}^2p_\ell^*,\label{eq:ldl1}\\
 (L_*)_{ik}&=
 \frac{S_{ik}-\sum_{\ell<k}(L_*)_{i\ell}(L_*)_{k\ell}p_\ell^*}
      {p_k^*},\qquad i>k.\label{eq:ldl2}
\end{align}
The finite symmetric matrix is initialized by outward
arithmetic on the represented records and exact tolerances.
The lower endpoint of each pivot interval is checked to be
strictly positive before passing to \eqref{eq:ldl2}.
Inductively each resulting interval encloses the exact
recursion evaluated at the mathematical entries of \(S\):
the base case has no summands, and the positive denominator
allows interval division at each subsequent step. Thus no
division by a potentially zero pivot is made. The recursion
produces the exact identity
\(S=L_*\operatorname{diag}(p_k^*)L_*^{\mathsf T}\).
Every \(p_k^*>0\), hence \(S\) is positive definite on
real vectors, and also on complex vectors by decomposing
into real and imaginary parts. The resulting finite
positivity proves the infinite-dimensional bound of
Lemma~\ref{lem:block}.

\section{The zero charge and the constant direction}
\label{sec:zero}
Write \(\mathsf A_0=M_a+C_0\) and \(g_*= \sqrt W\).
Our translation invariance in Lemma~\ref{lem:formbound}
permits replacing the shape profile \(F_0\) by
\(F_0-c\), where \(c=\int_X WF_0/\int_XW\).
With \(g=\sqrt W(F_0-c)\) we have \(g\perp g_*\).
Let \(P_*=I-g_*g_*^*/w_0\) be the orthogonal projection
away from the constant shape direction, where
\(w_0=\int_X W\).
The coarea identity \(\sum_iH_{i,0}1=p\) gives
\(U_0g_*=b\) with \(b(t)=\sqrt{t-1}p(t)\).
By the four-channel identity \(\sum_i a_i=12\) proved in Section~\ref{sec:receiver}, at most one channel exceeds \(T=17/2\). The pushforward identity \(\sum_i H_{i,0}1=p\) gives the full signed integral \(\int_0^9(t-1)p(t)^2\dd t\). By the same identity applied to the removed channels, which are disjoint at each shape, the removed integral is exactly \(\int_T^9(t-1)p(t)^2\dd t\). Subtracting gives the retained integral, and dropping its nonpositive part below 1 gives the upper bound:
\begin{align}
 U_0P_*U_0^*&=\mathsf A_0-bb^*/w_0,\label{eq:projGram}\\
 0<w_0&=\int_0^T(t-1)p(t)^2\dd t
                 \le\int_1^T b(t)^2\dd t.\label{eq:w0}
\end{align}
The ordered inequality in \eqref{eq:w0} uses the
nonpositive contribution on \(0<t<1\).
It will suffice to prove
\(\mathsf A_0-bb^*/w_0\le (99/100)I\):
indeed \((U_0P_*)(U_0P_*)^*=U_0P_*U_0^*\), so for
\(g=P_*g\) the squared norm \(\norm{U_0g}^2\) is at
most \(99/100\) times \(\norm g^2\).

Use the nonnegative signed lower approximation of
Section~\ref{sec:block}, with phase identically one.
Introduce
\[
 \widetilde b=\sum_i\ell_i h_i,\qquad e=b-\widetilde b .
\]
Here \(\ell_i\) is the stored dyadic choice (denominator
\(2^{24}\)) near \(1/\lambda\) at the cell midpoint; take
\(\ell_0=0\). The mass computations enclose
\(\int h^2,\int b^2\) and
\[
 \int e^2=\sum_i\int_{t-1\in I_i}
        h^2(1/\lambda-\ell_i)^2\dd t.
\]
On the first analytic tail \(e=b\), so
\eqref{eq:bsmall} supplies the missing upper.
The data and certification programs in
\texttt{M39-charge0-block} compute the enclosures and
prove \(\norm b^2<235,\ \norm e^2<3/50\); their outward
upper endpoints are respectively less than \(233.870\)
and \(0.052433\). For arbitrary complex \(G,E\) the
inequality
\[
 |G+E|^2 \ge (1-\eta)|G|^2-(\eta^{-1}-1)|E|^2
\]
follows from the nonnegativity of
\(\left|\sqrt{\eta}G+\eta^{-1/2}E\right|^2\).
Use \(G=\ip{u}{\widetilde b}\), \(E=\ip{u}{e}\),
and \(\eta=1/20\). By \eqref{eq:w0} and the mass
bounds, for all \(u\)
\begin{align*}
 -\frac{|\ip{u}{b}|^2}{w_0}
 &\le-\frac{|\ip{u}{b}|^2}{235}\\
 &\le -\frac{19}{4700}|\ip{u}{\widetilde b}|^2
        +\frac{19}{235}\norm e^2\norm u^2 .
\end{align*}
Define \(\gamma=19/4700,\ \varepsilon=19(3/50)/235\).
By the sign-preserving step condition \eqref{eq:sign-preserve}, the absolute residual row is \(R_0(t)-\sum_j|k_{ij}|m_j\), not their sum. Applying the Schur comparison in Lemma~\ref{lem:block} before the rank-one estimate gives the true projected comparison
\begin{equation}\label{eq:zero-comp}
 \mathsf A_0-bb^*/w_0\le
   M_{d_i^++\varepsilon}+C^{\rm step}-\gamma\widetilde b\widetilde b^*.
\end{equation}
It is important that the first rank-one inequality above
has a negative sign, hence the denominator upper bound
is the required direction.

The raw targets in \texttt{target.tsv} are all verified
on the 601 slabs (the first target is \(865076/2^{20}\)).
Put \(c_i=99/100-d_i^+-\varepsilon\).
The mass and LDL source \texttt{certify.cpp} verifies
every \(c_i>0\) and the positive definiteness of
\[
 S_0=\operatorname{diag}(c_i/m_i^+)-K+\gamma\ell\ell^{\mathsf T}.
\]
There are 64,335 positive upper-triangle entries in the
lower approximation, and the certified largest \(d_i^+\)
is less than \(0.904\); the minimum pivot lower endpoint
exceeds \(0.1763\).
To conclude, write \(v_i=\int uh_i\) as above. The
quadratic form of \(C^{\rm step}-\gamma\widetilde b\widetilde b^*\)
is \(v^*Kv-\gamma|\ell^{\mathsf T}v|^2\).
Positive definiteness and the disjoint-cell
Cauchy--Schwarz bound give
\[
 v^*Kv-\gamma|\ell^{\mathsf T}v|^2
 \le\sum_i(c_i/m_i^+)|v_i|^2
 \le\sum_i c_i\norm{u\one_{t-1\in I_i}}^2.
\]
Inserting this in \eqref{eq:zero-comp} yields
\(\mathsf A_0-bb^*/w_0\le(99/100)I\)
on the full radial Hilbert space. Apply
\eqref{eq:reduceU} with \(F_0-c\) to obtain
\begin{equation}\label{eq:zero-sector}
 \mathcal Q(f_0)/(4\pi)\ge \frac1{100}
                   \int_X W|F_0-c|^2 .
\end{equation}

\section{Charge 10 and the finite intermediate batches}
\label{sec:middle}
For \(|d|=10\), apply the signed block method without
projection. The phase polynomial is
\[
 T_5(q)=16q^5-20q^3+5q .
\]
Its derivative polynomial \(80q^4-60q^2+5\) has exactly
the four roots \(q=\pm(\sqrt5+1)/4,\ \pm(\sqrt5-1)/4\)
in \((-1,1)\). If the interval can contain any root,
use the full signed range \([-1,1]\); otherwise the hull
of the endpoint evaluations is valid by monotonicity.
These enclosures supply both signs and lower magnitudes
in \eqref{eq:sign-preserve}, and the absolute upper
enclosures in the raw row.
The program \texttt{M39-signed-block-charge10/data.cpp}
verifies the full 601-slab row and the signed lower
matrix, including every first-tail target.
With \(L=199/200\) in \eqref{eq:matrix} its
\texttt{certify.cpp} verifies all positive budgets and
pivots (61,598 nonzero upper-triangle coefficients).
The recorded largest \(d_i^+<0.907068\), and the
minimum pivot lower endpoint exceeds \(0.2005\).
Consequently \(\mathsf A_{\pm10}\le(199/200)I\).
No absolute-value matrix is used for this final comparison.

\subsection*{Shared geometric blocks for 121 further positive charges}
The sources in \texttt{M39-remaining-signed-batch}
apply Lemma~\ref{lem:block} to every even \(d\) in
\(14\le d\le128\) and \(130\le d\le254\).
In \texttt{base.cpp}, the geometric coefficient
\eqref{eq:coeff-ratio} and the \(q\)-interval are
stored in \texttt{base.tsv} using exact represented
hexadecimal endpoints; \texttt{coeff.cpp}
uses the common coefficient times the lower
absolute phase bound whenever that entire interval
has one sign. This lower magnitude is rounded
down to denominator \(2^{32}\).
The phase \(T_m(q)\), \(m=d/2\), uses
the critical points \(\cos(j\pi/m)\), \(1\le j<m\),
with exact critical values \((-1)^j\). They are computed
by the alternating Taylor enclosure described in
Section~\ref{sec:interval}; the code checks sorted
disjointness of the critical-point intervals.
The endpoint phase calculation uses \eqref{eq:Cheb}.
Including every possibly present critical value in the
hull proves the signed coefficient and its sign at all
points of the product cell. The degree of this polynomial
does not impose a Fourier-mode restriction on the input
triple space.

The required finite matrix bound is
\[
 \operatorname{diag}\!\left(
   \frac{999/1000-d_i^+}{m_i^+}\right)-K_d>0
 \qquad(d=14,16,\ldots,254).
\]
All 121 matrices are certified separately with
positive budgets and interval LDL. Their fixed distinct
row ceilings are in the charge-specific
\texttt{target-d.tsv} records. By the same argument as for
charge 10, each of these comparisons, together with
its verified row, proves
\(\mathsf A_d\le(999/1000)I\). We detail the row
verification to establish that the full collection,
rather than a sample of charges or radii, passes.

\subsection*{A periodic primitive and phase derivative}
Let
\[
 G(z)=\int_0^z\big(|\cos u|-2/\pi\big)\dd u .
\]
The mean of \(|\cos|\) over its period \(\pi\) is
\(2/\pi\), hence \(G\) has period \(\pi\).
Reflection about \(\pi/2\) changes the sign of \(G\),
so it suffices to estimate \(0\le z\le\pi/2\):
here \(G(z)=\sin z-2z/\pi\ge0\), because the concave
sine lies above its chord. Its tangent at \(a_*=881/1000\)
gives
\[
 G(z)\le\sin a_*-a_*\cos a_*+
                       (\cos a_*-2/\pi)z .
\]
By the alternating cosine upper polynomial at \(a_*\),
\[
 1-\frac{a_*^2}2+\frac{a_*^4}{24}-\frac{a_*^6}{720}
       +\frac{a_*^8}{40320}<\frac{226}{355}<\frac2\pi .
\]
The last comparison follows from \(\pi<355/113\).
Using the sine upper through \(a_*^9/9!\) and cosine
lower through \(-a_*^6/6!\) also gives
\[
 \sin a_*-a_*\cos a_*<211/1000 .
\]
Both polynomial inequalities are rational and are
checked by exact fraction arithmetic in the batch
coverage programs. Thus
\begin{equation}\label{eq:Gbound}
 \norm G_\infty<211/1000 .
\end{equation}
The phase derivative is also exact. From
\(\cos\phi=(t+s-4)/(2\sqrt{ts})\), differentiation with
fixed \(t\) gives
\[
 \partial_s(\cos\phi)=\frac{s-t+4}{4\sqrt t\,s^{3/2}},
 \qquad
 \partial_s\phi=-\frac{s-t+4}{2s\sqrt{P_*}}.
\]
Here \(1-\cos^2\phi=P_* /(4ts)\).
The half-angle substitution \eqref{eq:tau} yields
\begin{equation}\label{eq:phider}
 |\phi'_x(\tau)|=
 \frac{2|s-t+4|}{s(1+\tau^2)}
                \sqrt{\frac{8-v}{v_1-v}} .
\end{equation}
Indeed \(P_*=(v-v_0)(v_1-v)\) and
\(dv/\sqrt{(v-v_0)(8-v)}=4\dd\tau/(1+\tau^2)\);
multiplying \(\partial_s\phi\) by \(dv/d\tau\)
proves the identity. The active off-diagonal condition
\(0<s-1<15/2\) is an interval in \(\tau\), since
\(v\) increases. Thus on a cell whose active part has
\(0<m_j\le|\phi'_x|\le M_j\) (here \(m_j\) denotes a
derivative bound, not a mass), the phase is monotone
throughout that active interval. For an amplitude upper
\(O_j\) and full cell length \(\ell_j'\), changing variable
\(z=d\phi_x(\tau)\), using \(1/|\phi'_x|\le1/m_j\),
and integrating the periodic mean gives
\begin{align}
 \int_{\rm active} O_x|\cos(d\phi_x)|\dd\tau
 &\le \frac{O_j}{|d|m_j}
        \left(\frac{2}{\pi}|\Delta z|+2\norm G_\infty\right)\notag\\
 &\le\frac{O_j}{m_j}\left(\frac2\pi M_j\ell_j'
                                     +\frac{422}{1000|d|}\right).
 \label{eq:cellPhase}
\end{align}
Use this bound only when valid and smaller than the
ordinary pointwise phase upper. When the derivative
lower endpoint is not positive, retain the ordinary
upper; no oscillatory improvement is assumed on such a cell.

\subsection*{Grouped row coverage}
The programs \texttt{row-prune.cpp} and
\texttt{row-fast.cpp} share each \((x,\tau)\) geometric
interval enclosure among the charges but maintain a
separate outward upper integral for each.
On replacing an integration cell by two exact halves,
remove the stored represented upper contribution and
add the represented new upper contributions using
upward arithmetic. This gives a valid upper, since the
stored old contribution is the same number being removed.
A charge passes a whole outer \(x\)-interval only if
the upward difference of its integral upper from the
fixed target is strictly negative.
Any nonpassing charges are carried to both exact
half-intervals of \(x\); the charges accepted at the parent
need not be repeated because their bounds hold throughout
that parent. Induction on the actual finite splitting tree
proves coverage of every charge on every point of the
original slab if the algorithm accepts.
The full first batch has 58 positive charges and the second has 63 positive charges, which partition all 121 even integers from 14 through 254 without gaps. Their consolidated
logs certify all 601 slabs:
\[
 \begin{array}{c|c|c}
 d & \text{slabs verified} & \text{upper on maximal target violation}\\\hline
 14,16,\ldots,128 & 601 & -5.96\cdot10^{-11}\\
 130,132,\ldots,254 & 601 & -5.48\cdot10^{-12}
 \end{array}
\]
The displayed negative violations are rounded upwards
from the exact represented values. The latter batch
uses the fast endpoint implementation specified and
justified in Section~\ref{sec:interval} for 18 slabs;
the other 583 use the full interval implementation.
Both share the genuine geometric formulas and exact
targets. The accompanying verifiers check adjacency,
all specified charges, all strictly negative violations,
every positive finite-matrix certificate and the omitted
tail bound. Together with \eqref{eq:reduceU}, this proves
a sufficient shape-weighted gap of \(1/1000\) on every
even charge with \(14\le |d|\le254\), because negative
charges have the same real cosine Gram.

\section{Charges 4 and 6: spectral exclusion and a residual bound}
\label{sec:low}
For these two charges the proof isolates the top true
eigenvalue before certifying it. Use the same baseline
\(h\), 480 cells and signed block matrix as in
Section~\ref{sec:block}. The two phase polynomials and
their derivatives are
\[
 T_2(q)=2q^2-1,\quad T_2'(q)=4q,\qquad
 T_3(q)=4q^3-3q,\quad T_3'(q)=12q^2-3.
\]
Include the critical value \(-1\) at \(q=0\) for \(T_2\)
and the values \(1,-1\) at \(-1/2,1/2\) for \(T_3\).
This gives sign-preserving coefficient enclosures.
The \texttt{coarse.cpp} program of
\texttt{M39-low-temple} verifies all raw row ceilings
from the corresponding dyadic targets by the complete
601-slab partition and the analytic first tail.
Let \(\beta_4=9/10\), \(\beta_6=93/100\),
\(\kappa=1/100\), and
\[
 w=\sum_i z_i h_i,\qquad
 z_i\in2^{-20}\mathbb Z ,
\]
where \(z_i\) is the given list in the corresponding
\texttt{rank.tsv}. From the full residual-row estimate,
\(\mathsf A_d\le M_{d_i^+}+C^{\rm step}\).
The positive definiteness test now uses
\begin{equation}\label{eq:rank-up}
 S_d=\operatorname{diag}\!\left(
     \frac{\beta_d-d_i^+}{m_i^+}\right)-K+\kappa zz^{\mathsf T}.
\end{equation}
The exact LDL program \texttt{coarse-cert.cpp} verifies
each \(\beta_d-d_i^+>0\) and every pivot lower bound.
The largest \(d_i^+\) is less than \(0.871307\) for
\(d=4\) and \(0.899746\) for \(d=6\); the minimum
pivot lower exceeds \(0.06598\) and \(0.04764\),
respectively. Applying \eqref{eq:rank-up} to the
cell moments \(v_i=\int uh_i\), as in
Lemma~\ref{lem:block}, gives
\begin{equation}\label{eq:spec-exclude}
 \mathsf A_d\le \beta_d I+\kappa ww^*
\end{equation}
on the full radial Hilbert space. In particular the spectral
projection onto \((\beta_d,\infty)\) is at most
one-dimensional: if it had dimension at least two,
there would be nonzero \(u\) in that range with
\(\ip{u}{w}=0\). Its spectral measure is supported
strictly above \(\beta_d\) and has positive mass, yielding
\(\ip{\mathsf A_du}{u}>\beta_d\norm u^2\).
This contradicts \eqref{eq:spec-exclude}.
Thus the form comparison excludes not only competing
finite-matrix eigenvalues but all other spectrum above
\(\beta_d\).

\subsection*{An exact spectral-moment inequality}
Use a real, piecewise-linear function \(B\) given by
the 961 dyadic values in \texttt{candidate4.hpp}
or \texttt{candidate6.hpp}, at knots \(j/128\),
\(0\le j\le960\), divided by \(2^{20}\).
Both lists obey \(B(0)=0,\ |B|\le1\).
Define the actual vector \(u=hB\in L^2(1,T)\),
and constants
\[
 M_u=\norm u^2,\quad N=\ip{\mathsf A_du}{u}
                     =\norm{U_d^*u}^2,\quad \mu=N/M_u,\quad
 E_0=\norm{(\mathsf A_d-\lambda_0)u}^2 ,
\]
where \(\lambda_0=9942/10000\) or \(9877/10000\),
respectively. The mass computation below ensures \(M_u>0\).
If \(\mu>\beta_d\) then the spectral projection above
\(\beta_d\) is not zero. By \eqref{eq:spec-exclude} it
has exactly dimension one. Its range is invariant under
the bounded self-adjoint operator and hence consists of
eigenvectors with an eigenvalue \(\Lambda>\beta_d\).
All remaining spectrum is in \([0,\beta_d]\), because the Gram is positive. In particular \(\Lambda=\norm{\mathsf A_d}\) is an isolated simple eigenvalue, not a continuous-spectrum point.
For every \(s\) in this actual spectrum,
\((\Lambda-s)(s-\beta_d)\le0\); it vanishes at
\(\Lambda\) and is nonpositive below \(\beta_d\).
Let \(\nu\) be the probability spectral measure
of \(u/\sqrt{M_u}\).
Integrating and expanding,
\[
 (\Lambda+\beta_d)\mu-\Lambda\beta_d
                         -\int s^2\dd\nu(s)\le0,
\]
and subtracting \(\mu^2\) gives
\[
 (\Lambda-\mu)(\mu-\beta_d)
 \le \int (s-\mu)^2\dd\nu(s)=\frac{\norm{(\mathsf A_d-\mu)u}^2}{M_u}.
\]
The last expression is at most \(E_0/M_u\):
\(\int(s-\lambda_0)^2\dd\nu(s)=
\int(s-\mu)^2\dd\nu(s)+(\mu-\lambda_0)^2\).
Thus for \(M_{u,-}\le M_u\le M_{u,+}\), \(N_-\le N\le N_+\),
\(E_0\le E_+\), \(N_-/M_{u,+}>\beta_d\), we have
\begin{equation}\label{eq:temple}
 \Lambda\le \frac{N_+}{M_{u,-}}
              +\frac{E_+/M_{u,-}}{N_-/M_{u,+}-\beta_d}.
\end{equation}
Every quantity is computed for the actual vector and
actual integral operator, not an eigenvector of a sampled
matrix.

\subsection*{Norm and signed residual}
For the norm integrate exactly the mass density
\[
 h^2(t)B(t-1)^2=\max(x,1/10)p(1+x)^2B(x)^2 .
\]
The interval program \texttt{norm.cpp} uses
the 121 adjacent first-knot dyadic slabs
\([2^{-k},2^{1-k}]\), \(k=128,\ldots,8\),
and the remaining 959 intervals
\([i/128,(i+1)/128]\), \(1\le i\le959\).
Each is subdivided into 256 equal dyadic parts.
The lower and upper densities and the exact lengths
give the integral enclosures on the full partition;
the omitted tail is bounded above by \eqref{eq:hsmall}
and below by zero.

For the residual define the exact signed row action
\[
 S(t)=\frac{\mathsf A_d(hB)(t)}{h(t)}
  =\int_0^1 [D_x(\tau)B(x)+
             O_x(\tau)\cos(d\phi_x(\tau))B(y)]\dd\tau ,
\]
where \(D_x,O_x\) use the baseline weight in
\eqref{eq:row}. This expression is obtained by
substituting \(hB\) into the actual Gram kernel, without
taking an absolute value of the phase. The squared
residual is then
\[
 E_0=\int_1^T h(t)^2|S(t)-\lambda_0 B(x)|^2\dd t .
\]
For each radial product cell use the signed polynomial
interval and the interval for \(B(y)\); include zero if
the support can be inactive and take the hull of the
possible high-radius branches.
The program \texttt{residual.cpp} sums lower and upper
signed contributions on a covering partition of \(\tau\).
On an entire outer \(x\)-leaf the resulting interval for \(S\)
is therefore valid regardless of its width.
Its residual interval is squared and multiplied by
an upper-enclosed mass density and the leaf length.
All 1080 compact slabs in the norm partition are
covered, with target signed-row widths \(0.012\) and
\(0.02\) for the two charges respectively; acceptance
does not presume these widths are attained.
For \(0<x<u_0\), the exact analytic bound
\eqref{eq:tail} gives \(|S(t)|<2/5\) by \(|B|\le1\).
Since \(|\lambda_0 B|\le1\), the residual multiplier
is at most \((7/5)^2<2\). The remaining upper integral
is at most \(80u_0(130^2+260+2)\) by
\eqref{eq:hsmall}. In the final verifier all slab
endpoints and the exact represented residual upper rates
are aggregated using rational arithmetic.

\subsection*{Angular integration of the Rayleigh numerator}
Use the exact adjoint expression in Proposition~\ref{prop:Gram}
to compute \(N\) in the original two-dimensional shape
variables. In those variables
\begin{equation}\label{eq:rayleigh}
 N=\int_X \frac{\left|
      \displaystyle\sum_{\epsilon:\,1<a_\epsilon\le T}
       e^{id\arg B_\epsilon}
         A(a_\epsilon)\lambda(a_\epsilon-1)B(a_\epsilon-1)
       \right|^2}{W}\dd u\dd v .
\end{equation}
This follows because \(U_d^*u\) is the sum of
\(W^{-1/2}e^{id\arg B_\epsilon}\sqrt{a_\epsilon-1}u(a_\epsilon)\)
over the active channels. Substitute \(u=hB\) and use
\(\sqrt{a_\epsilon-1}\,h(a_\epsilon)
      = A(a_\epsilon)\lambda(a_\epsilon-1)\).
In particular the measure is the original ordinary shape
measure and no coarea approximation is present.

Split each angle into \([0,\pi/2]\) and its reflection
\(\pi-\vartheta\). For \(\vartheta\in[0,\pi/2]\) let
\(z=\tan(\vartheta/2)\in[0,1]\). Then
\[
 \cos\vartheta=(1-z^2)/(1+z^2),\quad
 \sin\vartheta=2z/(1+z^2),\quad
 \dd\vartheta=2\dd z/(1+z^2).
\]
The reflected angle negates the cosine while keeping
the sine, and has the same positive Jacobian.
Therefore \eqref{eq:rayleigh} is a sum over four copies
of the exact rational square \([0,1]^2\).
For \(d=4,6\) the unit phase in an active channel is
\(B_\epsilon^d/a_\epsilon^{d/2}\), a finite complex
rational expression because \(a_\epsilon>1\).

On each product rectangle enclose the four radii and
consider every admissible high branch, capping the retained
radii there by \(T\). Compute the numerator intervals
by the density and spline rules; include zero for a
possibly inactive term, and use \eqref{eq:boost} for
the small positive \(A\lambda\) factor.
The lower denominator uses Lemma~\ref{lem:W}.
When division by an interval separated from zero is
unavailable, the following exact Cauchy--Schwarz
fallback suffices:
\begin{equation}\label{eq:rayleighFallback}
 \frac{|\sum_\epsilon v_\epsilon|^2}{W}
 \le \frac{40}{9}\sum_{\epsilon:\,1<a_\epsilon\le T}
       A(a_\epsilon)\lambda(a_\epsilon-1)^2
                         B(a_\epsilon-1)^2 .
\end{equation}
Indeed \(|\sum_\epsilon v_\epsilon|^2\le4\sum_\epsilon
|v_\epsilon|^2\), and \(W\ge(9/10)A(a_\epsilon)\) for
each retained positive channel.
The resulting term is \(\max(x,1/10)p(1+x)B(x)^2\).
It has a finite upper through \(x=0\): on the first
spline segment \(B(x)=s_0x\) with a finite represented
slope, and \(x^2\log(2/x)\) increases on
\(0<x\le1/128\) since its derivative is
\(x(2\log(2/x)-1)>0\).
This provides an explicit envelope using
\(p(1+x)\le20\log(2/x)\).
Thus even boxes meeting a zero or branch switch can
be bounded without dividing through a potentially
vanishing \(W\).

\subsection*{A rigorously integrated gradient enclosure}
To reduce the width in \eqref{eq:rayleigh}, on regular
boxes the code also uses a derivative enclosure.
The branch (high channel or none) and active-set
conditions must be fixed over the box, and all singular
denominators separated from zero. For continuous spline
or \(\lambda\) transitions the enclosed derivative is
the hull of all slopes of the possible segments, or of
the two derivative formulas for the continuous kink
of \(\lambda\). Thus standard absolute continuity on
line segments justifies integration of these a.e.
derivatives. A true branch discontinuity does not use this
gradient rule.

We describe the elliptic derivative calculation explicitly.
Write \(\eta=1-m\) with the parameter convention
\(K(m)=\int_0^{\pi/2}(1-m\sin^2\theta)^{-1/2}\dd\theta\);
\(E(m)=\int_0^{\pi/2}(1-m\sin^2\theta)^{1/2}\dd\theta\).
The identity for the arithmetic--geometric mean
\cite[19.8.6]{DLMF} reads
\[
 \frac{E(1-\eta)}{K(1-\eta)}
 =1-\sum_{n=0}^{\infty}2^{n-1}c_n^2,\qquad
 a_0=1,\quad b_0=\sqrt\eta,\quad c_0=\sqrt{1-\eta},
\]
where \(a_{n+1}=(a_n+b_n)/2,\ b_{n+1}=\sqrt{a_nb_n}\),
and \(c_{n+1}=(a_n-b_n)/2\).
For \(n\ge0\),
\(a_{n+1}-b_{n+1}=(\sqrt{a_n}-\sqrt{b_n})^2/2
                     \le (a_n-b_n)/2\).
Thus, after the initial term, every successive positive
summand is at most half its predecessor. The sum of
the uncomputed tail commencing at a term is at most
twice that term. Interval evaluation of the finite
AGM iteration and this tail bound encloses the ratio.
It increases with \(\eta\), since the integral for
\(E(m)\) decreases and that for \(K(m)\) increases in
\(m\). Hence outward enclosures at the two complementary
parameter endpoints suffice throughout an interval.
By \eqref{eq:Kderivative},
\[
 \frac{\dd}{\dd\eta}K(1-\eta)
 =-\frac{K(1-\eta)(E(1-\eta)/K(1-\eta)-\eta)}
           {2\eta(1-\eta)},\qquad 0<\eta<1.
\]
Near \(\eta=1\) use instead the direct derivative under
the defining integral:
\[
 -\frac{\pi}{8\eta^{3/2}}
 \le\frac{\dd}{\dd\eta}K(1-\eta)\le-\frac{\pi}{8}.
\]
Its negative is one half of
\(\int_0^{\pi/2}\sin^2\theta
  (\cos^2\theta+\eta\sin^2\theta)^{-3/2}\dd\theta\);
the denominator before the exponent lies between
\(\eta\) and 1, and
\(\int_0^{\pi/2}\sin^2\theta\dd\theta=\pi/4\).
These two inequalities avoid a spurious division by
zero. All other derivatives are the interval chain,
product and quotient rules, with complex powers
differentiated componentwise. The density uses the
same complementary parameters as in
Section~\ref{sec:interval}.

Let \(D\) be one regular rectangle in the exact
rational square, \(\ell_1,\ell_2\) its side lengths,
\(z_*\) its center, and \(J_1,J_2\) enclosures of the
two partial derivatives of the full integrand \(H\)
(including the two Jacobian factors).
Subtract from \(H\) the affine function with the
same center value and each slope the midpoint of
\(J_i\). The residual derivative in coordinate \(i\)
has magnitude at most half the interval length
\(|J_i|\). Integrating along the coordinate path from
the center to \(z\) gives
\[
 |H(z)-H(z_*)-\sum_i \operatorname{mid}(J_i)(z_i-z_{*,i})|
 \le \sum_i |J_i|\,|z_i-z_{*,i}|/2.
\]
The affine contribution integrates to zero on the
centered box (apart from its constant term), and the
average of the absolute displacement in coordinate \(i\)
is \(\ell_i/4\). Hence
\begin{equation}\label{eq:gradient}
 \int_D H\in |D|H(z_*)+
 \left[-\frac{|D|(\ell_1|J_1|+\ell_2|J_2|)}8,\
       \frac{|D|(\ell_1|J_1|+\ell_2|J_2|)}8\right].
\end{equation}
The center value is itself interval-enclosed;
\eqref{eq:gradient} may be intersected with the
ordinary full-box enclosure because both are true
enclosures for the same integral. On a nonregular
box only the latter is used.

The implementation \texttt{angular-grad.cpp} starts
with a \(16\times16\) dyadic partition of each of the
four rational squares. Bisect a longest side of the
box of greatest integrated width. Every accepted leaf
encloses the entire integral on the box. Each split
has exactly adjoining dyadic children (strict interior
is checked). Remove the stored old endpoints,
add the corresponding new endpoints outward, and
sum the leaf integrals. The resulting interval
encloses \(N\), whether the refinement stops on
width or on its finite resource bound. No assumption
about a quadrature convergence rate is needed.

\subsection*{The certified spectral bounds}
The norm, signed-residual and angular-Rayleigh
calculations just described are combined by
\texttt{verify-logs.py}. It checks exact slab coverage,
uses rational arithmetic on hexadecimal represented
numbers, includes the analytic tails, and evaluates
\eqref{eq:temple}. The following values are displayed
with outward rounding; the code uses the sharper
actual enclosures:
\[
 \begin{array}{c|cc|cc|c}
 d&M_{u,-}&M_{u,+}&N_-&N_+&E_+\\\hline
 4&89.060&89.067&88.399&88.700&0.009771\\
 6&91.082&91.088&89.783&90.141&0.026421
 \end{array}
\]
For \(d=4\), these values imply
\[
 \frac{88.399}{89.067}>\frac9{10},\qquad
 \frac{88.700}{89.060}
 +\frac{0.009771/89.060}{88.399/89.067-9/10}
 <\frac{499}{500}.
\]
For \(d=6\) they give
\[
 \frac{89.783}{91.088}>\frac{93}{100},\qquad
 \frac{90.141}{91.082}
 +\frac{0.026421/91.082}{89.783/91.088-93/100}
 <\frac{199}{200}.
\]
These final rational inequalities follow by multiplication
by their positive denominators. With the full stored
enclosures, the upper endpoints of the two estimates
are less than \(0.997132\) and \(0.994868\).
The angular proof uses 1,255,627 and 1,200,000
rectangles respectively, throughout the complete
shape squares. Consequently
\[
 \mathsf A_{\pm4}\le(499/500)I,\qquad
 \mathsf A_{\pm6}\le(199/200)I .
\]
Combining with \eqref{eq:reduceU} proves the required
shape-weighted gaps \(1/500\) and \(1/200\), for
the two pairs of full charge spaces.

\section{One estimate for all charges of modulus at least 256}
\label{sec:high}
For the remaining infinite set of charges we use the actual
oscillatory row \eqref{eq:row}, with one common positive
spline \(B\). It has 481 nodal values from
\texttt{M39-high-TV-fused/weights.hpp}, the given
integers divided by 4096 at \(x=j/64\).
Its range lies in \([2360/4096,5372/4096]\).
Since the ratio of these endpoints is less than 3,
\eqref{eq:tailSpline} controls the entire near-one tail by
\[
 a+R_d\le 45/L+1242\sqrt{x}+54x+16xL<3/5
       \qquad(0<x\le2^{-128},\ L=\log(1/x)).
\]
This holds for every \(d\), as the tail proof used
only \(|\cos(d\phi)|\le1\).

The compact part uses a strengthened oscillatory
estimate that does not depend on an upper bound for \(|d|\).
On an ordered interval partition in \(\tau\), let \(O_j\)
be an amplitude upper on the \(j\)-th full cell, and
\(m_j,M_j\) lower and upper bounds for \(|\phi'_x|\)
on its active off-diagonal part, via \eqref{eq:phider}.
Let \(b_j\ge0\) be any finite nonnegative coefficient,
required to be zero if \(m_j\le0\).
On each active part the pointwise inequality
\[
 O_x\le b_j|\phi'_x|+\max(0,O_j-b_jm_j)
\]
holds: the right-hand side is at least
\(b_jm_j+\max(0,O_j-b_jm_j)\ge O_j\) when
\(b_j>0\), and for \(b_j=0\) it is \(O_j\).
The residual part can be integrated with
\(|\cos(d\phi_x)|\le1\) and the cell length \(\ell_j'\).

For the derivative part, note that a consecutive run
of cells with \(b_j>0\), intersected with the active
interval, has constant derivative sign. On every
individual active cell this follows from continuity
and the strict positive absolute derivative lower
bound. At each common active endpoint both neighboring
cell gates are valid; a sign change would force a
zero of the continuous derivative there, contradicted
by the gates. Between runs at least one coefficient is
zero. The active slice itself is one interval, since
\(s\) increases under the substitution. Its possible
trimming of leading and trailing cells does not
increase the variation
\(\TV(0,b_1,\ldots,b_N,0)\), the sum of absolute successive
differences of the indicated finite sequence, by the
triangle inequality. On one monotone run,
\[
 \begin{split}
  \int_{\text{active cell }j} |\phi'_x|
                           |\cos(d\phi_x)|\dd\tau
  &=\frac{2}{\pi}\int_{\text{active cell }j}|\phi'_x|\dd\tau\\
  &\quad+\frac{\epsilon}{|d|}
       \left[G\big(|d|\phi_x(\tau_{j,+})\big)
                    -G\big(|d|\phi_x(\tau_{j,-})\big)\right],
 \end{split}
\]
where \(\epsilon\) is the common sign of \(\phi'_x\)
and \(\tau_{j,\pm}\) are the active endpoints.
This follows from the definition of \(G\) in
Section~\ref{sec:middle}; \(\cos(d\phi_x)\) can be
replaced by \(\cos(|d|\phi_x)\).
Multiplying by \(b_j\) and summing, the endpoint
difference terms telescope into the two boundary terms
and the differences \(b_j-b_{j+1}\) at each internal
endpoint. Their absolute sum is bounded by the
supremum of \(|G|\) times the extended variation.
Adding the runs, using \eqref{eq:Gbound}, and adding
the residual part gives, for any \(0<D\le |d|\),
\begin{equation}\label{eq:TV}
 R_d\le \sum_j
    \left[\frac2\pi b_j M_j + \max(0,O_j-b_jm_j)\right]\ell_j'
    +\frac{211}{1000D}\TV(0,b_1,\ldots,b_N,0).
\end{equation}
The diagonal is added by its ordinary interval upper
sum. Since the total variation is nonnegative and \(1/|d|\le1/D\) whenever \(|d|\ge D\), the same bound applies simultaneously to the entire high-charge range. This proves \eqref{eq:TV} for every finite
choice of coefficients satisfying only the specified
sign and derivative gate. No assumption of a small
phase oscillation or a sampled charge is used.

For computational efficiency \texttt{row-fused.cpp}
selects a chain of neighboring nonnegative coefficients
to reduce the variation. The candidate selection uses
a finite layered minimization with the specified
dyadic levels and clipping. At each cell the chosen
represented \(b_j\) is set to zero if the lower
derivative gate fails and otherwise clipped to the
nonnegative cap. The final bound is always independently
evaluated by outward arithmetic of the right-hand
side of \eqref{eq:TV} using the true enclosed
\(m_j,M_j,O_j,\ell_j'\), with \(D=256\).
In particular the numerical selection does not need
to minimize the expression or find an optimal chain;
any accepted witness meets the exact analytic
inequality, and a failed choice is not a proof.
The earlier per-cell clipped rule obeys the same
theorem, so the two implementations can be combined
without changing the Schur weight.

The finite outer partition is the same 122 dyadic
and 479 uniform slabs used for the signed blocks.
For the first 371 slabs (122 dyadic and \(1\le i\le249\)),
\texttt{row-early.cpp} with \texttt{early-cert.tsv}
uses the clipped rule and verifies the entire row
with strict upper \(9999/10000\).
For the remaining 230 slabs (\(250\le i\le479\)),
\texttt{row-fused.cpp} with \texttt{caps.tsv}
checks the fused rule with strict upper
\(99999/100000\). Both use the same spline at every
point. Recursive outer subdivisions cover the
original slab exactly and are accepted only after
a full outward upper on the inner covering
partition. No interpolation between tested
radial values occurs. The original successful
records have maximal upper among the first group
\(0.9998999999770645\) and among the second group
\(0.9999899504459738\). The verifier checks their
represented values against the exact rational
ceilings and exact adjacency of all 601 slabs.
The analytic first tail has upper \(3/5\).
Both strict finite ceilings and the analytic tail are at most \(99999/100000\). Consequently the uniform bound
\[
 a(t)+R_d(t)\le99999/100000
\]
holds for the entire radial interval and for every
\(|d|\ge256\), not just a finite list of large
integers. Lemma~\ref{lem:Schur} proves the full
Gram bound and hence the sector inequality with
deficit \(1/100000\) by \eqref{eq:reduceU}.

\section{Assembly of the rotation sectors and equality}
\label{sec:assembly}
For \(d\in2\mathbb Z\), let \(f_d\in\mathcal H\)
be the simultaneous-rotation Fourier projection of
\(f\). With \(R_\theta f(v)=f(e^{i\theta}v_1,
e^{i\theta}v_2,e^{i\theta}v_3)\), this is the Bochner
\(L^2\) integral
\[
 f_d=\frac1{2\pi}\int_0^{2\pi}e^{-id\theta}R_\theta f\dd\theta.
\]
Only even charges occur because \(R_\pi f=f\).
Then \(R_\theta f_d=e^{id\theta}f_d\), and the
profile of \(f_d\) is \(e^{id\theta}F_d(u,v)\).
Fourier Plancherel on the common angular variable
gives convergence of the symmetric charge truncations
to \(f\) in the ordinary triple \(L^2\) norm.
The form \(\mathcal Q\) is continuous and bounded
by Lemma~\ref{lem:formbound}. Its polarization is
invariant under \(R_\theta\). In particular a polarized
term between charges \(d,e\) is unchanged by
rotating both inputs while multiplied by
\(e^{i(d-e)\theta}\). If \(d\ne e\), choose a rotation
with this multiplier not equal to 1. The term
must vanish. Therefore on any finite sum of distinct
charges the quadratic form is the sum of the forms
of its components.

The sector estimates obtained above are listed in the
following table; all use the common \(W\) in
\eqref{eq:defW}. The zero sector is after subtracting
its weighted mean, and the other sectors use the full
profile.
\[
 \begin{array}{c|c|c}
 \text{charge or modulus}&\text{sufficient gap}&\text{proof}\\\hline
 0&1/100&\text{Section }\ref{sec:zero}\\
 2&1/200&\text{Section }\ref{sec:direct}\\
 4&1/500&\text{Section }\ref{sec:low}\\
 6&1/200&\text{Section }\ref{sec:low}\\
 8,12&1/200&\text{Section }\ref{sec:direct}\\
 10&1/200&\text{Section }\ref{sec:middle}\\
 14,16,\ldots,128&1/1000&\text{Section }\ref{sec:middle}\\
 130,132,\ldots,254&1/1000&\text{Section }\ref{sec:middle}\\
 \text{every even } |d|\ge256&1/100000&\text{Section }\ref{sec:high}
 \end{array}
\]
There are no missing even charges. For a nonzero charge
the Gram depends on \(\cos(d\phi)\) and is the same
for \(-d\). The value \(c=\int_X WF_0/\int_XW\) in
\eqref{eq:zero-sector} equals \(c_f\), since integration
in the common rotation variable removes every
nonzero sector. The same mean holds for every
symmetric truncation containing zero.
Apply the orthogonal sector estimates to a finite
sum \(f^{(D)}=\sum_{|d|\le D}f_d\), \(d\) even,
to obtain
\[
 \frac{\mathcal Q(f^{(D)})}{4\pi}
 \ge\frac1{100000}\sum_{|d|\le D}\int_X
                     W|F_d-c_f\one_{\{d=0\}}|^2 .
\]
The ordinary \(L^2\) convergence implies weighted
\(L^2\) convergence because \(W\) is bounded and
depends only on the shapes. Weighted angular Parseval
in turn gives the full sum
\[
 \sum_{d\in2\mathbb Z}\int_X W|F_d-c_f\one_{\{d=0\}}|^2
 =\frac1{2\pi}\int_0^{2\pi}\int_X W|F-c_f|^2 .
\]
Pass to the limit using continuity of \(\mathcal Q\);
this is \eqref{eq:main}.
If \(\mathcal Q(f)=0\), the integral on its right is
zero. Because \(W>0\) a.e., \(F=c_f\) a.e. on the
complete relative-angle space, and independent antipodality
implies \(f=c_f\) throughout the original space up to
a null set. For constants, \(h_c=c\rho\) and
\(h_{|c|^2}=|c|^2\rho\); their two terms in
\eqref{eq:Q} cancel. This proves both directions
of the equality statement and completes the proof of
Theorem~\ref{thm:main}.

\begin{corollary}
The signed six-fold inequality of Carneiro, Foschi,
Oliveira e Silva and Thiele, \cite[Conjecture 1.4,
Eq.~(1.10)]{CFOT}, holds for every nonnegative antipodal
\(g\in L^2(\Sa^1)\).
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:main} to
\(f(v_1,v_2,v_3)=g(v_1)g(v_2)g(v_3)\).
This independently antipodal tensor belongs to
\(\mathcal H\) since \(\norm f_2^2=\norm g_2^6\).
After changing the sign of the second triple,
the signed square expression on the constraint
\(S(v)=S(w)\) has density
\[
 \int (|s|^2-1)
     \left[2\rho(s)h_{f^2}(s)-2h_f(s)^2\right]\dd s .
\]
Indeed expanding \((f(v)-f(w))^2\), both square
terms give \(\rho h_{f^2}\) by interchange of the
two triples and the mixed term gives \(h_f^2\).
This is \(2\mathcal Q(f)\ge0\), which proves the
stated signed assertion.
\end{proof}

\section*{AI assistance and author responsibility}
OpenAI ChatGPT assisted with mathematical reasoning, literature examination, editing and LaTeX typesetting. The authors take full responsibility for the content of this paper.

\end{document}